\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs,tikz}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Short sums of modular inverses and primes in arbitrary residue classes},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ov}{\overline}

\newcommand{\cD}{\mathcal D}

\newcommand{\cE}{\mathcal E}
\newcommand{\cM}{\mathcal M}

\newcommand{\cL}{\mathcal L}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\op}{\mathrm{op}}

\newcommand{\PP}{\mathbb P}
\newcommand{\st}{\sideset{}{^*}\sum}

\newcommand{\F}{\mathbb F}
\newcommand{\T}{\R/\Z}
\makeatletter
\renewcommand*\l@section{\vskip2.8pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother

\begin{document}
\begin{center}
{\LARGE\bfseries Short sums of modular inverses and primes\\[4pt]
in arbitrary residue classes\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $0<\delta<1/514$ and $Y=X^{1/2+\delta}$.
We give conditions on the sizes of two integers $V,W$ with
$VW\mid\ell$ under which the primes up to $X$ satisfy
a Bombieri--Vinogradov estimate on the resulting family of moduli
$\ell\le Y$. Both the reduced residue class and the endpoint
may be chosen separately for each modulus. The two divisors
can be composite, and the cofactor is arbitrary.
The family has positive lower density in every $(cY,Y]$
with $0\le c<1$ fixed. The lower bound exceeds $10.24\%$
at level $0.50125$, $7.52\%$ at level $0.5015$ and $2.69\%$
at level $0.5018$.

We bound the moments of short sums of modular inverses,
allowing many disjoint intervals for each multiplier.
Fourier inversion gives a sixth moment for short Kloosterman
sums averaged over the multiplier and the additive twist.
In a trace with six indices, primes common to several labels
can shorten the modulus in this moment. We use the translations
in the twist supplied by these same primes to estimate the
resulting sums. A second moment of weighted divisor counts
gives the numerical proportions.
\end{abstract}
\tableofcontents
\clearpage
\section{Two divisors of the modulus}\label{sec:classes}

Consider a modulus $\ell\le X^{0.50125}$ divisible by
a product $VW$ with
\begin{equation}\label{eq:box}
       X^{0.022}\le V\le X^{0.024},\qquad
       X^{0.083}\le W\le X^{0.086}.
\end{equation}
We will estimate the distribution of primes for all these
moduli together. One may take $V$ and $W$ prime, or form
them from much smaller primes. The cofactor $\ell/(VW)$
can itself be a large prime. We will allow a different
worst class for each $\ell$, even among moduli with the
same cofactor.

For $\ell\ge1$ put
\[
 E(f;X,\ell)=\max_{(a,\ell)=1}\ \max_{0\le y\le X}
 \abs{\sum_{n\le y}f(n)
     \left(\ind_{n\equiv a\bmod\ell}
                -\frac{\ind_{(n,\ell)=1}}{\varphi(\ell)}\right)} .
\]
We take $f$ to be the von Mangoldt function $\Lambda$ or the
indicator $\ind_\PP$ of the primes. We seek a family $\cD$
of moduli up to $Y$ for which
\begin{equation}\label{eq:prime}
          \sum_{\ell\in\cD}E(f;X,\ell)\ll_A X(\log X)^{-A}
                     \qquad(A>0).
\end{equation}
The Bombieri--Vinogradov theorem \cite{Bomb,Vino,IK} gives
this for all $\ell\le X^{1/2}(\log X)^{-B(A)}$.
Elliott and Halberstam \cite{EH} conjectured that one can
take all moduli up to $X^\theta$ for every fixed $\theta<1$.
Here we prescribe the sizes of just two divisors.

\begin{thm}\label{th:family}
Fix $0<\delta<1/514$ and $\eta>0$. Put $Y=X^{1/2+\delta}$.
Let $\cD=\cD(X,\delta,\eta)$ consist of those positive integers
$\ell\le Y$ which admit $V,W\ge1$ with $VW\mid\ell$
and the following properties. Write $v=\log_X V$, $w=\log_X W$.
Require at least one row of
\begin{equation}\label{eq:rows}
\begin{array}{c|cc}
     s & \text{lower condition}&\text{upper condition}\\ \hline
     6 & 18\delta<v & 13v+23\delta<1/2\\
     8 & 16\delta<v & 17v+31\delta<1/2
\end{array}
\end{equation}
and, for some $j\in\{1,2,3\}$, require
\begin{equation}\label{eq:range}
 \begin{split}
   1/10+17\delta/5 &< v+w\le 0.14,\\
          jv+6\delta &< w < 1/10-3\delta-(4-j)v/5 .
 \end{split}
\end{equation}
In each strict inequality used, require a gap of at least $\eta$.
Then \eqref{eq:prime} holds for both functions, with the
implied constant also depending on $\delta$ and $\eta$.
\end{thm}

For \eqref{eq:box} use $s=8$ and $j=2$.
We have $17v+31\delta\le0.44675$ and $v+w\ge0.105>0.10425$.
The lower bound required for $w$ is at most $0.0555$, and
the upper bound at least $0.08665$. For an example using
$s=6$ take $\delta=0.0018$,
\[
      0.033\le v\le0.034,\qquad 0.0734\le w\le0.0741 .
\]
Now $13v+23\delta\le0.4834$ and $v+w\ge0.1064>0.10612$.
Taking $j=1$ leaves room up to $0.0742$ even at $v=0.034$.

\begin{thm}\label{th:density}
For each $\delta$ as in Theorem~\ref{th:family} and
all sufficiently small fixed $\eta>0$ the lower density
\[
   \liminf_{X\to\infty}
      \frac{\#\{\ell\in\cD:cY<\ell\le Y\}}{(1-c)Y}
\]
is positive for every fixed $0\le c<1$, even with $j=1$
required in \eqref{eq:range}. For $\eta=10^{-7}$
it exceeds the following percentages for the indicated
choices of $j$, where $d=10^6\delta$.
\begin{equation}\label{eq:table}
\setlength{\arraycolsep}{3.4pt}
\begin{array}{c|rrrrrrrrr}
 d &1000&1200&1250&1500&1600&1667&1800&1900&1940\\ \hline
 j=1&5.58&5.08&5.05&2.75&2.11&2.14&1.31&0.64&0.15\\
 \text{all }j&11.64&10.50&10.24&7.52&5.67&4.46&2.69&0.70&0.15
\end{array}
\end{equation}
\end{thm}

For example, for any fixed $A>0$ and all sufficiently large $X$,
more than $10.24\%$ of the integers in $(Y/2,Y]$ for $Y=X^{0.50125}$
satisfy $E(f;X,\ell)\le (X/\ell)(\log X)^{-A}$ for both functions.
Indeed \eqref{eq:prime} with $2A$ allows $O_A(Y(\log X)^{-A})$
exceptions in $\cD$. We use the whole family in this count
and count each modulus only once. Prime moduli lie outside it.

\subsect{Why a sixth moment?}
In a convolution on two intervals of equal length $\sqrt X$,
fix $q=\ell/V$ and let $V$ vary around $R$. At the
upper end of our range, $\sqrt X/q$ is about $R^{1-u}$
where $u=\delta/v$. For one $q$ we want to save a power
on $X/q$, the sum of the expected counts over $V$.
As $X/q$ is about $\sqrt X R^{1-u}$, the required
saving over the scale $\sqrt X R$ of the matrix
estimate is greater than $R^u$. Squaring and taking
a trace of order $s$ raises this requirement to $R^{2su}$.

In the trace a congruence will constrain $s-2$ frequencies.
The two others supply a multiplier for a Kloosterman sum.
In the simplest case its modulus is of order $R^2$ and the
length is $R^{1+u}$. At $s=6$ our estimate for the sixth
moment of the normalized sum saves $R^{7/3+5u}$,
up to arbitrarily small powers. Two powers of $R$ pay for
the two free frequencies. The count of the constrained ones
gives a further $R^u$. Thus we need $1/3+6u>12u$, or
$v>18\delta$. At the other end the Weil bound at modulus
$q$ requires $q$ larger than $R^{12+24u}$ by a power.
This gives $13v+23\delta<1/2$, and the two inequalities
meet at $\delta=1/514$. The eighth moment admits smaller $V$
and increases the lower bound for the proportion at some levels.

Repeated prime factors between the labels of the trace affect
both the length and the modulus of the short sum. We keep
two kinds of paths of length two in the Fourier expansion.
One averages the additive twist over translates. The other
yields an orthogonality relation in a free frequency.
Together they allow the size tests in \eqref{eq:rows}
without conditions on the prime factors of $V$.

\subsect{Comparison and dependencies}
Maynard \cite[Theorems~1.1--1.3]{May} studies uniform classes
above the square root. His first theorem has an error term
proportional to the excess in the exponent, his second fixes
the class on a factor as the other factor varies, and his third
uses a minorant. We use his estimate for a convolution
with three smooth factors \cite[Proposition~5.4]{May}.
For a fixed nonzero class see, for example,
\cite{BFI,BFIerr,MayI,LiMulti}. Li \cite[Theorem~1.1]{LiFixed}
announces a positive excess for that problem with all moduli.
Taking the maximum inside the sum in \eqref{eq:prime}
allows the projection of the class to a common factor
of several moduli to vary among those moduli.

For this maximum, Myung \cite[Theorems~1.6 and 1.7]{Myung}
announces level $0.501$ for $X^{0.00006}$-smooth moduli
and levels $0.50005$ and $0.5002$ for two families with
four prescribed primes and a cofactor. The level $0.5015$ in
\cite[Theorem~1.7(4)]{Myung} concerns a smooth balanced
fourfold convolution. In
\eqref{eq:box} one may, for example, require a prime factor
of size $X^{0.022}$ to $X^{0.024}$.

Earlier work \cite[Theorems~1.1 and 1.2]{Div}
gave a lower density exceeding $43\%$ at level $0.50001$
and level $0.500225$ with two prescribed divisors.
In \cite[Theorems~1.1 and 1.2]{Trees} the upper limit
for the level was $1/2+1/674$, using three prescribed factors.
There the lower bound for the proportion at level $0.5012$
was $1.5\%$. In that result the product of the first two
factors has at most three prime factors, all of size exceeding
$X^{6\delta}$. For the products near the centre we now sum over an
arbitrary factor of the modulus. The same estimate applies
whether the longer variable falls short of the modulus or
exceeds it.
For products of two primes in other ranges the moduli can be
unrestricted \cite{Sampling,Step}.

For $j=1$ the estimates for unbalanced products come directly
from \cite[Propositions~5.1 and 5.2]{May}. For $j=2,3$ we
use \cite[Proposition~2.1]{Div} as an input. We specify
its hypotheses in Section~\ref{sec:primes}, where we also
give the reduction to products following \cite[\S7]{Bal}.
The short sum estimates in Sections~\ref{sec:inverses}
and~\ref{sec:dual} are independent of these inputs.
Sections~\ref{sec:cycle}--\ref{sec:weight} develop the
trace argument of \cite[\S\S2,4,5]{Bal},
\cite[\S\S8--10]{Div} and \cite[\S\S6--8]{Trees}.
We give the details to justify the shorter trace and
the treatment of repeated primes. Sections~\ref{sec:density}
and~\ref{sec:certificate} count moduli.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
mathematical arguments, writing, programming, bibliographic
checks and internal reviews. The Python supplement evaluates
the density bounds by integer arithmetic and checks finite
identities and examples. The Lean file verifies
the centred Fourier identity in Section~\ref{sec:weight},
a tensor product bound and selected inequalities among exponents.
The analytic estimates and the main theorems are proposed
proofs. They have not been formally verified. No part is
claimed to have been verified and understood by a human.

\section{Many intervals for each multiplier}\label{sec:inverses}

Write $e(z)=\exp(2\pi i z)$, $e_d(z)=e(z/d)$,
$\T=\R/\Z$, and interpret quotients in $e_d$ using modular
inverses. A star on a sum of residues restricts it to the units.
All intervals in sums stand for their integer points.
In upper bounds a factor $D^{o(1)}$ permits a loss
$O_\eps(D^\eps)$ for every $\eps>0$, with dependence also
on fixed parameters. We use $(a,b)$ and $[a,b]$ for the gcd
and lcm, and $\tau$ for the divisor function.

For squarefree $D\ge2$ set
\begin{equation}\label{eq:P}
 P_D(x,n)=\prod_{p\mid D}
     \ind_{p\nmid n}\big(e_p(c_p x/n)+\lambda_p\big),
       \qquad p\nmid c_p,\qquad |\lambda_p|\le C/p .
\end{equation}
The local factor is zero at a pole. Taking
$c_p=(D/p)^{-1}\bmod p$ and $\lambda_p=0$ gives the ordinary
phase $e_D(x/n)$ on units. We allow the constants for use
with centred Kloosterman sums. They are fixed throughout a moment.

\begin{thm}\label{th:inverses}
Let $k\ge2$ be a fixed integer. For each unit $x\bmod D$
choose $\theta_x\in\T$. Take $j=k$ if all $\theta_x=0$,
or $j=k-1$ for arbitrary $\theta_x$, requiring $j\ge2$.
Suppose
\[
           D^{1/j}\le U\le D^{1/2+1/(2j)} .
\]
For each $x$ choose a set $\mathcal Y_x$ of residues modulo $D$
with circular spacing at least $U$. Put
\[
 E(x,y)=\frac1U\max_{I\subset[0,U]}
       \abs{\sum_{n\in I} P_D(x,y+n)e(n\theta_x)}
\]
where $I$ runs over intervals. Then
\begin{equation}\label{eq:inv}
      \st_{x\bmod D}\sum_{y\in\mathcal Y_x}E(x,y)^{2k}
              \ll D^{o(1)}\frac{D^{1+1/j}}{U^2}.
\end{equation}
\end{thm}

For a single interval per multiplier the centre and the
interval may thus both be chosen to maximize the sum.
We need the sum over many centres for an integrated moment.
For example at $U=\sqrt D$, $k=j=3$ the bound is
$D^{1/3+o(1)}$, even with about $\sqrt D$ intervals at
each $x$. We will use the theorem with fixed constant changes
in the lengths and spacing. Shorter intervals are included,
and longer ones can be split into boundedly many pieces.
A fixed reduction of the spacing is handled by partitioning
the centres into a bounded number of separated sets.

For a product of two comparable primes, a single centre
per multiplier and $k=j=3$, \cite[Lemma~4.1]{Residues}
gives this power for the ordinary phase on a shorter range
of lengths ending at the square root scale.
For joint averages over both coefficients of
$e_D(x/n+an)$ on a fixed interval see the discussion in
\cite[Theorem~11.2]{EbJoint}. We use no estimate from that preprint.

Our proof uses averaging as in the Burgess method and
type I estimates such as \cite{KMS,FKMS}. For a dilation $a$
we take many representatives of every class modulo $a$.
With several centres at each $x$, two intervals far apart
can become close after dilation. We use a second moment
to restrict the number of centres before counting these pairs.

\subsect{The complete moment}
For $1\le V\le D$ put
\[
 F(b,z)=\max_{I\subset[-V,V],\,\theta}
         \abs{\sum_{v\in I}P_D(b,z+v)e(v\theta)}
\]
with $\theta=0$ for $j=k$ and $\theta\in\T$ for $j=k-1$.
Then
\begin{equation}\label{eq:fullinv}
      \st_{b\bmod D}\sum_{z\bmod D} F(b,z)^{2k}
       \ll D^{o(1)}\left(DV^{2k}+D^2V^{2k-j}\right).
\end{equation}

First consider an interval with no twist. Open the moment
and take absolute values of the complete averages over
$b,z$ for each tuple of indices. At a prime $p>k$ consider
the two multisets of $k$ indices from the sum and its
conjugate. If they differ modulo $p$, the local average
is $O_{k,C}(1/p)$. This is immediate for terms containing
$\lambda_p$ or its conjugate. For the other term, outside
the poles, the coefficient of $c_p b$ is a sum of simple
fractions $1/(z+v)$ with signed multiplicities.
It is nonzero as a rational function because some multiplicity
is nonzero of absolute value at most $k$. It has at most
$2k-1$ zeros. Except at these the mean over units $b$
is $-1/(p-1)$. At all other primes use $O_{k,C}(1)$.

Equal integer multisets contribute $O_k(V^k)$ up to $D^{o(1)}$
before multiplying by the number of $b,z$. Otherwise cancel
equal integer indices across the two multisets until $l\ge1$
remain on either side. Mark an index $a$ on the first side
and call the remaining indices on the second side
$b_1,\ldots,b_l$. All primes of multiset equality divide
$\prod_i(a-b_i)$, a nonzero integer. By the Chinese
remainder theorem the absolute complete mean is
\[
           \ll D^{-1+o(1)}\prod_{i=1}^l(D,a-b_i) .
\]
The bounded primes $p\le k$ cost only a constant here.
For each $a$ the sum of $(D,a-b_i)$ over $b_i\ne a$
is $O(V\tau(D))$ by summing multiples of divisors of $D$.
The cancelled indices have $O_k(V^{k-l})$ choices.
Summing gives at most $D^{-1+o(1)}V^{2k}$ off the diagonal.

For a free twist, the maximum of the $2k$-th power
is at most $O_k(V)$ times its integral, since each Fourier
coefficient of this nonnegative polynomial is bounded by
the constant term. The integral requires equality of the
two sums of indices over the integers. Thus $l\ge2$ off
the diagonal, and another index on the first side, different
in position from the marked one, is determined. This saves
the factor $V$ just spent, except on the diagonal, where
the cost is now $O(D^{o(1)}V^{k+1})$ before summing over $b,z$.

To include the interval maximum, partition any interval
into at most two members of a fixed dyadic grid at each
scale. Use H\"older at logarithmic cost and sum over all
members. At any one scale the boxes of $2k$ indices are
disjoint. The preceding bounds on absolute complete means
therefore apply to the sum over all boxes at that scale.
This proves \eqref{eq:fullinv}. The untwisted calculation
also applies with bounded fixed weights on the indices,
independent of $b,z$.

\subsect{How many centres can give large values?}
Browning and Haynes \cite[Theorem~2]{BH} give a second
moment over disjoint intervals of comparable length for the
ordinary inverse phase at prime modulus. Here we include
the interval maximum and the common twist. For fixed $x$ we have
\begin{equation}\label{eq:parks}
             \sum_{y\in\mathcal Y_x} E(x,y)^2
                  \ll D^{1+o(1)}/U^2 .
\end{equation}
Indeed, every normalized Fourier coefficient of
$n\mapsto P_D(x,n)$ is $O(D^{-1/2+o(1)})$ by the
Weil bound for Kloosterman sums \cite[Chapter~11]{IK}
and the Chinese remainder theorem. The constant term
$\lambda_p$ contributes $O_C(1/p)$ at each local frequency.

Use a dyadic grid inside each translate of $[0,U]$.
For length $L$ the starting points $a$ taken together
have bounded multiplicity on arcs of length $L$, since
the starts are $L$ apart within each grid and only boundedly
many grids can meet such an arc. We may partition them
into a bounded number of sets with circular spacing $\gg L$.
For a grid interval starting at $a$, Fourier expansion
gives, up to a scalar of modulus one,
\[
    \sum_{b\bmod D} c_x(b)e_D(ab)
              \sum_{0\le i<L} e\big(i(b/D+\theta_x)\big)
\]
where $c_x(b)$ are the coefficients just bounded.
In both directions from $-D\theta_x$ take successive
blocks of frequencies of length $D/L$, indexed by
$r\ge0$. The inner sum is $O(L/(1+r))$ on block $r$.
By the additive large sieve \cite[Chapter~7]{IK} at the
points $a/D$, the squared norm over the starts of the
contribution of this block is
\[
             \ll (D/L)(D/L)D^{-1+o(1)}
                                  L^2/(1+r)^2 .
\]
Sum the square roots over $r$. This costs $D^{1/2+o(1)}$
in norm at each scale. Dyadic decomposition and division
by $U$ give \eqref{eq:parks}. Here it matters that the
twist is common to all the centres for this $x$.

Set $V=\lceil D^{1/j}\rceil$. By \eqref{eq:parks} the
contribution to \eqref{eq:inv} from $E(x,y)\le V^{-1/2}$ is
\[
             \ll D^{2+o(1)}U^{-2}V^{1-k}
                    \le D^{1+o(1)}V/U^2 .
\]
Of the other pairs retain those with $T<E(x,y)\le2T$
in one dyadic range. Let $K_x$ be the number of retained
centres for $x$ and $J=\sum_x K_x$. Now
\begin{equation}\label{eq:K}
                  K_x\ll D^{1+o(1)}V/U^2 .
\end{equation}

\subsect{Collisions under dilation}
Put $A=U D^{-1/j}$. For $A\le a\le2A$, $(a,D)=1$,
use all integers $0\le i<aV$. Let $\rho(b,z)$ count
quadruples $(x,y,a,i)$ with $(x,y)$ retained and
\[
             b=x/a,\qquad z=(y+i)/a\pmod D .
\]
We claim that
\begin{equation}\label{eq:collisions}
        \sum_{b,z}\rho(b,z)\ll JA^2 V,\qquad
        \sum_{b,z}\rho(b,z)^2\ll D^{o(1)} JA^2V.
\end{equation}
The first bound counts the choices. For the second,
$x,a,a'$ determine $x'=xa'/a$. For each pair $y,y'$
the congruence
\[
              a'i-ai'\equiv ay'-a'y\bmod D
\]
has $O(1)$ integer lifts for its left side since
$aa'V\ll AU\ll D$. Each lift gives $O(V(a,a'))$ pairs
$i,i'$, using the residue of $i$ modulo $a/(a,a')$.
Moreover we need the centres $a'y$ and $ay'$ to be
within $O(AU)$ modulo $D$.

Let $B_x(l)$ count ordered pairs of retained centres for
the same $x$ with
$\norm{l(y-y')/D}_{\T}\le C_0 AU/D$, where the norm
is distance to the nearest integer and $C_0$ is a large
constant. The number of pairs of centres for $x,x'$
above is
\[
       \ll \sqrt{B_x(a')B_{x'}(a)}
       \le \tfrac12\big(B_x(a')+B_{x'}(a)\big).
\]
Indeed partition the circle into arcs of length comparable
to $AU$, count pairs from nearby arcs and apply Cauchy--Schwarz
to the counts on the arcs. A single arc suffices when
$AU\asymp D$. By symmetry and
$\sum_{a\asymp A}(a,a')\ll A D^{o(1)}$ it remains to show
\begin{equation}\label{eq:Bcentres}
           \sum_{A\le l\le2A} B_x(l)\ll D^{o(1)}A K_x .
\end{equation}
Write $\omega=AU/D\asymp U^2/(VD)$. If $\omega$ is bounded
below use \eqref{eq:K}. Otherwise on $\|t\|_\T\le C_0\omega$
we majorize one by a constant times $\omega$ times the
Fej\'er kernel of order $\lfloor c/\omega\rfloor$ with
$c>0$ small enough. This bounds the left side by a constant
times
\[
    \omega A K_x^2+
     \omega\sum_{A\le l\le2A}\sum_{1\le h\ll1/\omega}
                         \abs{\sum_y e_D(hly)}^2 .
\]
Use \eqref{eq:K} for the first term. Each integer $hl\ll D/U$
has $D^{o(1)}$ representations. The additive large sieve on
the points $y/D$, of spacing at least $U/D$, gives at most
$D^{o(1)}\omega(D/U) K_x$ for the second term.
This proves \eqref{eq:Bcentres} and hence \eqref{eq:collisions}.

\subsect{Using every representative}
Fix an arbitrarily small $\eps>0$ and first let $A>D^\eps$.
There are $A D^{-o(1)}$ admissible $a$ by inclusion--exclusion.
Each $0\le n\le U$ has exactly $V$ representations
\[
             n=i+av,\qquad 0\le i<aV,\quad |v|\le V ,
\]
since every representative $i$ of its class works by $U\le aV$.
For fixed $i$ the interval condition on $n$ gives an interval
for $v$, and
\[
 P_D(x,y+i+av)e((i+av)\theta_x)
       =P_D(b,z+v)e(i\theta_x)e(av\theta_x).
\]
Divide by $V$, average over $a$, and use $U\asymp AV$.
By H\"older, \eqref{eq:fullinv} and \eqref{eq:collisions},
\begin{align*}
 JT&\ll\frac{D^{o(1)}}{A^2V^2}\sum_{b,z}\rho(b,z) F(b,z)\\
 &\le\frac{D^{o(1)}}{A^2V^2}
       \left(\sum\rho\right)^{1-1/k}
       \left(\sum\rho^2\right)^{1/(2k)}
       \left(\sum F^{2k}\right)^{1/(2k)}
 \ll D^{o(1)} J^{1-1/(2k)}
                    \left(\frac D{A^2V}\right)^{1/(2k)} .
\end{align*}
For $A\le D^\eps$ take just $a=1$ and
$V'=\lceil U\rceil$ in place of $V$. For fixed $x,z$,
the number of $(y,i)$ with $z=y+i$ is bounded by the
spacing. The same calculation gives $JT^{2k}\ll D^{1+o(1)}/V'$,
which costs at most an extra $O(D^\eps)$.
Summation over the $O(\log D)$ levels and the arbitrary
choice of $\eps$ prove Theorem~\ref{th:inverses}.

\section{Short Kloosterman sums}\label{sec:dual}

For squarefree $D\ge2$ write
\[
 K_D(z)=\frac1{\sqrt D}\st_{a\bmod D}e_D(a+z/a),
\]
\[
 L_p(z)=\ind_{p\nmid z}\left(K_p(z)-\frac1{(p-1)\sqrt p}\right),
      \qquad L_D(z)=\prod_{p\mid D}L_p(z).
\]
Here $p$ denotes a prime. In the last product we reduce the
same $z$ at every prime. Write $K$ for either $K_D$ or $L_D$.
For fixed $\psi$ smooth of compact support set
$W=\widehat\psi$, with $\widehat\psi(\xi)=\int\psi(v)e(-v\xi)\dd v$.
For a unit $x\bmod D$, $H\ge1$ and $c\in\Z$ put
\[
 G_{x,c}(\theta)=\frac1H\sum_{n\in\Z}
          W((n-c)/H)K(xn)e(n\theta),\qquad G_x=G_{x,0}.
\]

\begin{thm}\label{th:moment}
Let $k\ge2$ be a fixed integer. For $G_x$ we have
\begin{equation}\label{eq:moment}
 \frac1{\varphi(D)}\st_{x\bmod D}\int_\T |G_x(\theta)|^{2k}\dd\theta
    \ll D^{o(1)}
 \begin{cases}
   D^{k-2+1/k}H^{1-2k}, &D^{1/2-1/(2k)}\le H\le D^{1-1/k},\\
   H^{-k},              &D^{1-1/k}<H\le D,\\
   D^{1-k}/H,           &D<H .
 \end{cases}
\end{equation}
The same bounds hold if $|G_x(\theta)|$ is replaced by
\[
      \max_{I\subset[-H,H]}\frac1H
                 \abs{\sum_{n\in I}K(xn)e(n\theta)} .
\]
\end{thm}

For instance, at $H=\sqrt D$ we obtain $D^{-7/6+o(1)}$
for the sixth moment. For the fourth moment of the smooth
sum with $L_D$ see \cite[Lemma~5.1]{Trees}. We also record
the effect of taking a supremum over the twist.

\begin{prop}\label{prop:maximum}
Let $j=k\ge2$ for intervals inside $[-H,H]$ or $j=k-1\ge2$
for intervals of length at most $2H$ anywhere on the line.
For $D^{1/2-1/(2j)}\le H\le D^{1-1/j}$,
\begin{equation}\label{eq:maximum}
  \st_{x\bmod D}\left(\frac1H\max_{\theta,I}
        \abs{\sum_{n\in I} K(xn)e(n\theta)}\right)^{2k}
             \ll D^{k-1+1/j+o(1)}H^{2-2k}.
\end{equation}
\end{prop}

For a prime $p$, Kerr, Shparlinski, Wu and Xi
\cite[Theorem~3.1 and (3.2)]{KSWX} treat a common interval
of units with no twist. At $H=\lfloor\sqrt p\rfloor$,
after dividing their sum by $H\sqrt p$, their (3.2)
gives $p^{1/r+o(1)}$ for the sum over multipliers of
the $24r/7$-th powers, $r\ge2$ an integer.
At $k=r$, \eqref{eq:maximum} gives this bound for the
$2r$-th powers with both maxima on $[-H,H]$.
For general transfer of bounds on short sums by the discrete
Fourier transform see \cite[Theorem~1.2]{FKMRRS}.
Here the position of the dual interval records the angle
of the twist, which lets us integrate over that angle.

\begin{proof}[Proof of both results]
With the normalised finite Fourier transform, the coefficient
at $a\bmod p$ of $n\mapsto L_p(xn)$ is
\begin{equation}\label{eq:localdual}
    p^{-1/2}\ind_{p\nmid a}\left(e_p(x/a)+\frac1{p-1}\right).
\end{equation}
Indeed, for $a\ne0$, summing over all $n$ first in the
Kloosterman term selects the variable $x/a$. Deleting $n=0$
adds $1/p$ inside the brackets and the centring adds
$1/(p(p-1))$. At $a=0$ the two terms cancel.
Hence the normalized coefficient at $a\bmod D$
of $n\mapsto L_D(xn)$ is $D^{-1/2}P_D(x,a)$ with
$c_p=D/p\bmod p$ and $\lambda_p=1/(p-1)$,
since the local frequency is $a/(D/p)\bmod p$.
For $K_D$ the coefficient is $D^{-1/2} e_D(x/a)$ at units
and zero otherwise, by orthogonality. This gives
\eqref{eq:P} with the ordinary phase.

Write $\theta=(y+z)/D$ with $y\in\{0,\ldots,D-1\}$
and $0\le z<1$. Fourier expansion and Poisson summation with
$U=D/H$ give
\begin{equation}\label{eq:dual}
 G_{x,c}((y+z)/D)=D^{-1/2}\sum_{r\in\Z}
       P_D(x,r-y)e\big(c(r+z)/D\big)\psi((r+z)/U).
\end{equation}
For $U\ge1$ only $|r|\ll_\psi U$ matter.
In the first range of \eqref{eq:moment} partition the
circle of residues into cells with integer lengths
comparable to $U$. For fixed $y$ the sum touches
$O_\psi(1)$ cells in the variable $r-y$, with bounded
multiplicity. Each cell is used for $O_\psi(U)$ values of $y$.
Summation by parts on each cell with $c=0$ costs a bounded
multiple of the maximum interval sum there, uniformly in $z$.
Apply Theorem~\ref{th:inverses} with $j=k$ to the cell starts.
Thus the integrated moment is at most
\[
 D^{o(1)}\frac U{D^2}D^{-k}U^{2k}
                    \frac{D^{1+1/k}}{U^2}
       =D^{k-2+1/k+o(1)}H^{1-2k}.
\]
In the second range apply the complete moment
\eqref{eq:fullinv} directly, at fixed $z$ with the
bounded weights in \eqref{eq:dual}. This gives at most
\[
             D^{-k+o(1)}(U^k+U^{2k}/D)\ll D^{o(1)}H^{-k}
\]
by $U^k\le D$. In the third range \eqref{eq:dual} gives
$|G_x|\ll D^{-1/2+o(1)}$ on a set of measure $O_\psi(D/H)$
and zero elsewhere, as required.

For \eqref{eq:maximum} use $c=0$ in the first case,
and in the second take an integer $c$ within one of the
midpoint of $I$. Summation by parts in \eqref{eq:dual}
reduces to a bounded number of intervals of length $U$,
with twist $c/D$ only in the second case. For each $x$
we may take the worst such interval and choose $c$ and
$\theta$ separately. Applying Theorem~\ref{th:inverses}
with one centre per $x$ gives
\[
   \st_{x\bmod D}\max_{\theta,c}|G_{x,c}(\theta)|^{2k}
      \ll D^{-k+o(1)}U^{2k}D^{1+1/j}/U^2
       =D^{k-1+1/j+o(1)}H^{2-2k}
\]
with $c$ restricted to zero when $j=k$.

To pass to sharp intervals choose $\psi$ so that $W$
does not vanish on $[-2,2]$, by dilating a test function
of integral one. Convolve $G_{x,c}$ on $\T$ with the
polynomial of coefficients $\ind_I(n)/W((n-c)/H)$,
taken as zero off $I$. By bounded variation and geometric sums
its absolute value at $\alpha$ is bounded independently of
$I,c$ by a constant times $\min(H,\|\alpha\|_\T^{-1})$.
This has integral $O(\log(2H))$ and proves
\eqref{eq:maximum}. In the first two ranges of \eqref{eq:moment}
the same common majorant and the convolution inequality
give the assertion with the maximum inside the integral.
When $H>D$, expand $K(xn)$ directly on the interval.
The closest grid point to $\theta$ gives a bound
$D^{-1/2+o(1)}\min(1,D/(H\|D\theta\|_\T))$ after normalization.
The other points give in total $O(D^{-1/2+o(1)}D/H)$ by the
harmonic sum. Integration of the $2k$-th power gives the
last line even for arbitrarily large $H$.
\end{proof}

\subsect{A type I consequence}
At $H=\sqrt D$, for $M$ distinct unit multipliers
$x$ and complex weights $\alpha_x$, H\"older and
Cauchy--Schwarz give
\[
 \sum_x |\alpha_x|\max_{\substack{\theta\in\T\\ I\subset[-H,H]}}
         \abs{\sum_{n\in I}K(xn)e(n\theta)}
   \ll D^{o(1)}\|\alpha\|_2 M^{1/2} H
                       (D^{1/k}/M)^{1/(2k)}.
\]
For comparison, for prime modulus and $k\ge3$ the type I
estimate in \cite[Theorem~1.3(1)]{FKMS} has $D^{3/(2k)}$
in place of $D^{1/k}$ at this length for a common dyadic
interval and no twist. That theorem covers a much wider
class of trace functions and also allows powers of the
summation variable. Here the Fourier transform of the
rank two sum has the special form \eqref{eq:P}.

\section{A bilinear estimate near the centre}\label{sec:cycle}

Write $n\sim N$ for $N<n\le2N$. For $t_i\sim R$
squarefree and coprime to a given integer $q$ choose units
$a_{t_i}\bmod t_i$, $b_{t_i}\bmod q$ independently.
We call the integers $t_i$ labels. Define
\begin{equation}\label{eq:kernel}
 C_{t_i}(m,n)=\prod_{p\mid t_i} C_{p,a_{t_i}}(m,n),\qquad
 C_{p,a}(m,n)=\ind_{mn\equiv a\bmod p}
                    -\frac{\ind_{p\nmid mn}}{p-1}.
\end{equation}
By orthogonality the product retains the characters
of conductor $t_i$ in the variable part of the modulus.
Even labels give zero and can be dropped.

\begin{prop}\label{prop:centre}
Choose $(s,\sigma)=(6,1/18)$ or $(8,1/16)$.
For real $t\ge u\ge0$ put
\begin{equation}\label{eq:param}
 v_0=\max(u,t/4),\quad m_0=\max(2u,t),\quad
 \gamma=m_0-2u,\quad n_0=m_0-t .
\end{equation}
Suppose for fixed $C,\kappa>0$ that
\begin{equation}\label{eq:qsize}
        v_0\le\sigma-\kappa,\qquad
         R^{2s+4s v_0+\kappa}\le q\le R^C .
\end{equation}
There exist constants $\zeta,\xi_0>0$ depending only on
these fixed choices with the following property.
If, for $K_N=N/q$ and $K_M=M/q$,
\begin{equation}\label{eq:lengths}
 \abs{\log_R K_N-(1+\gamma-n_0)}\le\zeta,\qquad
 \abs{\log_R K_M-(1-t)}\le\zeta ,
\end{equation}
then for arbitrary complex coefficients of modulus at most one
\begin{equation}\label{eq:local}
 S=\abs{\sum_{t_i} c_{t_i}
    \sum_{\substack{n\sim N,\ m\sim M\\mn\equiv b_{t_i}\bmod q}}
         \alpha_n\beta_m C_{t_i}(m,n)}
        \ll_{C,\kappa}\sqrt{MN}\, R^{1-u-\xi_0}.
\end{equation}
The outer sum uses distinct labels as above.
\end{prop}

Here $t$ without subscript is a size parameter.
Since $\gamma-n_0=t-2u$, at the nominal lengths we have
$qR=R^u\sqrt{MN}$ and $N/M=R^{2(t-u)}$.
When $t>2u$, $N$ is longer than $qR$.
We keep track of the corresponding shorter Fourier sum.
Take a small fixed $\xi>0$ after $\kappa$ and take
$0<\zeta<\xi/4$. We will allow factors $R^{O_s(\xi)+o(1)}$
in estimates with a fixed power to spare, specifying where
we use the gap. Changes to $\xi$ and $\zeta$ only require
taking these constants small enough in this order.

\subsect{Crossing the indices}
Choose fixed smooth real functions $\chi,\psi$ supported on
$[1/2,3]$ and equal to one on $[1,2]$. For a unit $w\bmod q$
form the fibres
\[
          \mathcal I_i(w)=\{n\in[N/2,3N]\cap\Z:
                          n\equiv w/b_i\bmod q\},
            \qquad b_i=b_{t_i},
\]
one for each admissible label $t_i$. On their disjoint union
form the real symmetric matrix $B(w)$ with entries
\begin{equation}\label{eq:B}
 B_{i n_i,j n_j}(w)=\frac{\chi(n_i/N)\chi(n_j/N)}{R}
    \sum_{m\equiv b_i b_j/w\bmod q}
          \psi(m/M)^2 C_{t_j}(m,n_i)C_{t_i}(m,n_j).
\end{equation}
The crossed labels are essential. In the square after
Cauchy--Schwarz in $m$, the two conditions
$mn_i\equiv b_j,\ mn_j\equiv b_i\bmod q$ give
$w=b_i b_j/m$ and hence $n_i\in\mathcal I_i(w)$,
$n_j\in\mathcal I_j(w)$. The possible $n_i$ no longer
depend on $j$. Extending the $m$ sum by the smooth weight
before expanding gives
\[
 S^2\ll MR\st_{w\bmod q} z(w)^*B(w)z(w),\qquad
 z_{i n_i}=\overline{c_{t_i}}\alpha_{n_i},\quad
                    \norm{z(w)}_2^2\ll RN/q ,
\]
where $\alpha$ is zero outside its original interval. The expansion
uses $z_{i n_i}\overline{z_{j n_j}}$, which gives the displayed
quadratic form by symmetry. We used
$K_N\ge1$ to count the elements of a fibre.

The matrix of $C_{p,a}$ on the units modulo $p$ is a permutation
minus the orthogonal projection onto constants. It vanishes on
the zero row and column. Its norm is at most one, as is that of
$C_t$ on the classes modulo $t$ by tensor products. In an
$n$ or $m$ fibre each residue modulo $t$ occurs at most
$O(1+K_N/R)$ or $O(1+K_M/R)$ times. Repeating rows or columns
costs the square root of the largest multiplicity in operator
norm. Thus the square of the norm of one edge $C_t$, with a
smooth factor at each end, is
\begin{equation}\label{eq:edge}
         \ll(1+K_N/R)(1+K_M/R)\ll R^{\gamma+2\zeta}.
\end{equation}
We have allowed a factor $R^\zeta$ for each of the two
perturbations in \eqref{eq:lengths}. Consequently each block
of $B$ has operator norm
$\ll R^{-1+\gamma+2\zeta}$, being $1/R$ times a product
of two such matrices. The possible $m$ in the block
lie in one fibre.

\subsect{Two paths in the trace}
Set $k=s/2$ and let $C(w)$ be the sum in $B(w)^k$ restricted
to paths of labels $t_0,\ldots,t_k$ satisfying
\begin{equation}\label{eq:mask}
 \begin{split}
       (t_i,t_{i+1})&\le R^{m_0+\xi}\qquad (0\le i<k),\\
       (t_{i-1},t_{i+1})&\le R^{2m_0+2\xi}\qquad (1\le i<k).
 \end{split}
\end{equation}
We claim that uniformly in $w$,
\begin{equation}\label{eq:masktrace}
     \norm{B}_{\op}^s\ll R^{-s(2u+\xi/2)}+\tr(CC^*).
\end{equation}
Indeed, impose the first restriction on the blocks of $B$
to get $B_0$. At most $R^{1-m_0-\xi+o(1)}$ blocks per row
or column are removed by summing over divisors of the fixed
label. Schur's bound on the matrix of block norms gives
$\norm{B-B_0}_{\op}\ll R^{-2u-\xi+2\zeta+o(1)}$.
It suffices to treat $\lambda=\norm{B_0}_{\op}\ge R^{-2u-\xi/2}$.

Expand by inclusion--exclusion the second restriction in
$B_0^k$. Each maximal run of $b\ge1$ consecutive violations
uses $b+1$ edges of the path. Separate runs have disjoint
edges, though they may share an endpoint. Each term is a
matrix product of the sums for these runs and the unrestricted
powers of $B_0$ between them. For one run, fixing the
first label gives $O(R)$ choices for the second and
$O(R^{1-2m_0-2\xi+o(1)})$ for each new label, by comparison
with the label two steps back. The same holds in reverse.
Using the block bounds and Schur gives norm at most
\[
 R^{(b+1)(\gamma+2\zeta)-2b(m_0+\xi)+o(1)}
       \le R^{-(b+1)(2u+\xi-2\zeta)+o(1)}
                =o(\lambda^{b+1}).
\]
Here $2b\ge b+1$. Thus $\norm{C-B_0^k}_{\op}=o(\lambda^k)$.
By symmetry $\norm{B_0^k}_{\op}=\lambda^k$, so
$\tr(CC^*)\ge\norm{C}_{\op}^2\gg\lambda^{2k}$.
This proves \eqref{eq:masktrace}.

By H\"older in $w$, for Proposition~\ref{prop:centre}
it now suffices to show for some fixed $\xi_1>0$
\begin{equation}\label{eq:tracegoal}
        \frac1q\st_{w\bmod q}\tr(C(w)C(w)^*)
                         \ll R^{-2su-\xi_1}.
\end{equation}

\subsect{A cycle with repeated primes}
Read indices modulo $s$. In the trace, a tuple
$\mathbf t=(t_1,\ldots,t_s)$ occurs with weight $R^{-s}$.
Its sum before this weight is
\begin{equation}\label{eq:cycle}
 Z(\mathbf t,w)=
 \sum_{\substack{n_i\equiv w/b_i,\ m_i\equiv b_i b_{i+1}/w\bmod q\\
                                      1\le i\le s}}
 \prod_i\chi(n_i/N)^2\psi(m_i/M)^2
            C_{t_{i+1}}(m_i,n_i) C_{t_i}(m_i,n_{i+1}).
\end{equation}

Set
\[
  f_i=(t_{i-1},t_{i+1}),\qquad g_i=(t_i,t_{i+1}),\qquad
       T_i=(t_{i-1},t_i,t_{i+1}).
\]
The two paths of \eqref{eq:masktrace} impose $g_i\le R^{m_0+\xi}$
everywhere and $f_i\le R^{2m_0+2\xi}$ except at their two
joins, at opposite vertices. For $s=6,8$ the pairs of labels
defining the two exceptional $f_i$ are disjoint.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.94cm,y=1cm,
 every node/.style={inner sep=2pt},thick]
 \foreach \i/\j in {0/{i-1},2/i,4/{i+1},6/{i+2}}{
  \node (n\i) at (\i,0) {$n_{\j}$};}
 \foreach \i/\j in {1/{i-1},3/i,5/{i+1}}{
  \node (n\i) at (\i,-1.15) {$m_{\j}$};}
 \draw (n0) -- node[above right] {$t_i$} (n1);
 \draw (n1) -- node[above left] {$t_{i-1}$} (n2);
 \draw[ink,very thick] (n2) -- node[above right] {$t_{i+1}$} (n3);
 \draw[ink,very thick] (n3) -- node[above left] {$t_i$} (n4);
 \draw (n4) -- node[above right] {$t_{i+2}$} (n5);
 \draw (n5) -- node[above left] {$t_{i+1}$} (n6);
\end{tikzpicture}
\caption{At $m_i$ the two highlighted edges use $t_{i+1}$ and $t_i$.
A prime on the left highlighted edge is isolated there if it
divides neither $t_{i-1}$ nor $t_i$. It can occur elsewhere in
the cycle.}\label{fig:cycle}
\end{figure}

\subsect{Fourier expansion}
Use the periods $U_i=t_{i-1}t_{i+1}$ and $V_i=t_i t_{i+1}$
at $n_i,m_i$ respectively, even in the presence of a gcd.
Let $\mathcal F(\mathbf h,\mathbf k)$ be the average over
$z_i\bmod U_i,y_i\bmod V_i$ of
\[
 \prod_i C_{t_{i+1}}(y_i,z_i)C_{t_i}(y_i,z_{i+1})
                     e_{U_i}(h_i z_i/q)e_{V_i}(k_i y_i/q).
\]
By Poisson summation on each pair of residue conditions,
\begin{equation}\label{eq:poisson}
 Z(\mathbf t,w)=(K_NK_M)^s\sum_{\mathbf h,\mathbf k}
       W(\mathbf h,\mathbf k)\mathcal F(\mathbf h,\mathbf k)
                          e_q(Aw+B/w)
\end{equation}
where
\begin{align}
 W&=\prod_i\widehat{\chi^2}(h_iK_N/U_i)
              \widehat{\psi^2}(k_iK_M/V_i),\notag\\
 A&=\sum_i\frac{h_i}{b_i U_i},\qquad
 B=\sum_i\frac{k_i b_i b_{i+1}}{V_i}\pmod q.\label{eq:AB}
\end{align}
Here $A,B$ denote residues. Truncate the frequencies at
\begin{equation}\label{eq:H}
 H_N=\frac{R^{2+2\xi}}{K_N},\qquad
 H_M=\frac{R^{2+2\xi}}{K_M},\qquad H_i=H_M/g_i .
\end{equation}
The error is smaller than any fixed negative power of $R$
by rapid decay, since the transform arguments at the thresholds
are $\gg R^{2\xi}$. Before the small losses the two frequency lengths are
$R^{1+n_0-\gamma}$ and $R^{1+t}$. In particular
\begin{equation}\label{eq:Hbounds}
    H_i\ge R^{1-n_0},\qquad
         H_N\ge R^{2m_0+2\xi}
\end{equation}
for large $R$, since $t-m_0=-n_0$ and
$1+n_0-\gamma>2m_0$ with room to spare by $m_0\le4\sigma$.

\subsect{Local factors}
For each prime $p$ retain just the edges whose labels are
multiples of $p$ in Figure~\ref{fig:cycle} around the full
cycle. At every vertex of degree two the period contains $p^2$
but the kernels only depend on the class modulo $p$. Summation
over the lifts forces
\begin{equation}\label{eq:multiples}
                           f_i\mid h_i,\qquad g_i\mid k_i .
\end{equation}
Different connected components use disjoint residue variables.
For a single isolated edge with label divisible by $p$,
and units $\lambda,\mu$ from the Chinese remainder theorem,
the normalized transform is
\[
 p^{-2}\sum_{x,y\bmod p} C_{p,a}(x,y)e_p(\lambda h x+\mu k y)
                      =p^{-3/2} L_p(a\lambda\mu hk).
\]
Indeed the term $xy=a$ gives the Kloosterman sum for unit
frequencies, and the subtracted average gives the centring
constant. If a frequency vanishes, both terms cancel.

Extract $p^{-3/2}$ per edge also on longer components.
There are two edges per occurrence of $p$ in the tuple.
The resulting prefactor in \eqref{eq:poisson} is
\begin{equation}\label{eq:scale}
      (K_NK_M)^s\prod_i t_i^{-3}
            \ll R^{s+4\xi s}(H_N H_M)^{-s}.
\end{equation}
At fixed $\mathbf h$, after the divisibilities
\eqref{eq:multiples}, all components with at least two edges
together contribute an expansion
\begin{equation}\label{eq:additive}
       \sum_\nu c_\nu\prod_j e(\theta_{\nu j} k_j),
             \qquad \sum_\nu |c_\nu|\ll R^{o(1)}\prod_i f_i g_i,
\end{equation}
independent of $w$. To see this use the local residue choices
as indices and keep their additive phases. For a path of $a\ge2$
edges the mean absolute product of kernels is at most $(2/p)^a$
by summing successively at leaves. Relative to the extracted
scale this costs at most $2^a p^{a/2}\le2^a p^{a-1}$.
There are $a-1$ vertices of degree two. For a full cycle
drop one edge of modulus at most one. The loss is at most
$2^{a-1}p^{a/2+1}\le2^{a-1}p^a$, with $a$ vertices of degree
two. Each such vertex supplies a factor $p$ in $\prod f_i g_i$.
The remaining constants cost $R^{o(1)}$ by the divisor bound.
This proves \eqref{eq:additive}.
The isolated factors are $O(R^{o(1)})$ in total by Weil.

We will need a stronger estimate for the terms from longer
paths. For any three consecutive indices we can divide
the right hand side of \eqref{eq:additive} by
\begin{equation}\label{eq:triples}
                         T_j T_{j+1}T_{j+2}.
\end{equation}
Indeed, for each prime its occurrences in this list form
one run, since divisibility of $T_j$ and $T_{j+2}$ implies
divisibility of $T_{j+1}$. A run of $b$ triples gives
$2b+2$ consecutive edges. For instance $T_j$ uses
the four edges along $n_{j-1},m_{j-1},n_j,m_j,n_{j+1}$,
and the next triple extends this by two edges.
A path of length $a\ge2b+2$ saves at least $b$ powers
of $p$ since $a-1-a/2\ge b$. A full cycle saves
$s-1\ge b$. This proves \eqref{eq:triples} using only
components of length at least four.

\section{How many frequencies to constrain}\label{sec:conductors}

Let $q'\mid q$ and $y=\log_R q'$. We will count solutions
of $A=0\bmod q'$ by leaving at least two adjacent $h_i$
free. The determinant argument in \cite[\S4]{Bal} and
\cite[Lemma~9.1]{Div} gives a saving at each step where
a congruence lifts to an equality. As in \cite[\S7]{Trees}
we bound the number of possible lifts at one additional
step. Two details will matter. The frequency length can
be shorter than $R$, and when it is longer the first step
saves more than a factor $R$.

\subsect{Revealing the labels in order}
Let $1\le H\le R^2$ and $HR\le R^{b_0-\xi}$.
\begin{lem}\label{lem:det}
For $0\le m\le s-2$ let $\cM_m(\mathbf t)$ be the largest
multiplicity of any residue modulo $q'$ as a value of
\[
        \sum_{i=2}^{m+1}\frac{h_i}{b_i t_{i-1}t_{i+1}},
                  \qquad |h_i|\le H,\qquad f_i\mid h_i .
\]
An empty sum has maximum multiplicity one.
For $y\ge m b_0$,
\begin{equation}\label{eq:det}
 R^{-s}\sum_{\mathbf t}\cM_m(\mathbf t)
    \prod_{i=2}^{m+1}f_i \ll R^{o(1)}(1+H/R)^m .
\end{equation}
For $m<s-2$ and still $y\ge m b_0$, the same estimate with
$m+1$ in place of $m$ holds at extra cost
\begin{equation}\label{eq:partial}
                      1+R^{(m+1)b_0-y}.
\end{equation}
We may sum over all label tuples. Both estimates hold for
any rotation of the positions.
\end{lem}

\begin{proof}
Fix $t_1,t_2$ and reveal the next labels in order.
At step $i$ we introduce $h_i$ and $t=t_{i+1}$.
Its coefficient is $C/t$ with $C=1/(b_i t_{i-1})$
already determined and invertible modulo $q'$.
Consider differences of representations of one target.
After division by $C$ they give
\begin{equation}\label{eq:fresh}
 h/t\equiv\sum_{j=1}^{i-2}a_j u_j\bmod q',\qquad
 |h|,|a_j|\le2H,\qquad f=(t,t_{i-1})\mid h .
\end{equation}
Here $h$ is the difference of the two new numerators,
the $a_j$ are signed differences of the preceding ones,
and all $u_j$ are independent of $t$.

Consider the solutions of \eqref{eq:fresh} for all choices
of the new label. Choose a maximal linearly independent
family over $\Q$ of the integer vectors $(a_j)$ in these
solutions. Write $r\le i-2$ for the rank, $h_\nu^*/t_\nu^*$
for the corresponding fractions and $D$ for a nonzero
minor of order $r$, with empty minor one.
By Cramer's rule any other vector, multiplied by $D$,
is an integer linear combination of these vectors with
coefficients $D_\nu$ bounded, like $D$, by $r!(2H)^r$.
Hence
\[
  \underbrace{D\prod_\nu t_\nu^*}_{E} h
       -t\sum_\nu D_\nu h_\nu^*
                     \prod_{\lambda\ne\nu}t_\lambda^*
                  =l q',\qquad l\in\Z .
\]
In particular when $r=0$ this reads $h=lq'$.
No division by $D$ modulo $q'$ has been used.
The integer $E$ is nonzero, of size $R^{O(1)}$ and fixed
before the new $t$ is chosen. The left side has size
$O((HR)^{r+1})$. When $r+1\le m$ we have $l=0$ for
large $R$ by $HR\le R^{b_0-\xi}$ and $y\ge mb_0$. At an
additional step $r+1\le m+1$ there are at most a constant
times \eqref{eq:partial} possible values of $l$.

For any target with a representation, fix one reference
representation. For fixed $l$ we have $Eh\equiv lq'\bmod t$.
Since $f\mid h$, this requires $f\mid lq'$ and restricts
$h/f$ to a single residue modulo $(t/f)/(t/f,E)$ if
soluble. This gives
$O(1+(H/R)(t/f,E))$ possibilities for the new numerator.
Each leaves at most the preceding maximum multiplicity.
To pay the new factor $f$ in the sum use
\[
 \sum_{t\sim R} f(t/f,E)
  \le \sum_{d\mid t_{i-1}}d\sum_{a\le2R/d}(a,E)
                   \ll R\tau(t_{i-1})\tau(|E|)=R^{1+o(1)}.
\]
Thus the mean growth per step is at most
$R^{o(1)}(1+H/R)$, with the cost \eqref{eq:partial}
at most once. Trivial summation of the unused labels
completes the proof.
\end{proof}

For $m=s-2$ and $y\ge(s-2)b_0$ we have also
\begin{equation}\label{eq:weighted}
 R^{-s}\sum_{\mathbf t}
   \frac{g_1 g_2}{T_2}
   \cM_{s-2}(\mathbf t)\prod_{i=2}^{s-1}f_i
             \ll R^{o(1)}(1+H/R)^{s-3}.
\end{equation}
At the first step there is at most one $h_2$ for a given
target since $q'>2H$. Use the following mean in place
of the factor $1+H/R$. The weight $g_1$ has average
$O(R^{o(1)})$ in $t_1,t_2$. By squarefreeness
\[
       g_2 f_2/T_2=(t_3,t_1t_2/g_1)
\]
has the same bound on average in $t_3$ for fixed $t_1,t_2$.
The later steps are unchanged. Reversing the path allows
$g_{s-1}g_{s-2}/T_{s-1}$ in place of $g_1g_2/T_2$.
The maximum over targets in the lemma allows the omitted
frequencies to have coefficients involving the last label
revealed.

\subsect{Large and intermediate conductors}
Let $d_A=q/(q,A)$ and put
\[
                c=4+4s v_0-(s-2)n_0 .
\]
First consider $d_A>R^c$. Put
\[
   d=q/(q,A,B),\quad q'=q/d,\quad \lambda=\log_R d>c,
                \qquad y=\log_R q' .
\]
The Weil bound \cite[Lemma~10.4]{May} gives
\begin{equation}\label{eq:Weil}
        \frac1q\abs{\st_{w\bmod q}e_q(Aw+B/w)}
                            \le\tau(d)/\sqrt d .
\end{equation}
At fixed $d$ retain the congruences $A=B=0\bmod q'$
after taking absolute values. The number of choices of $d$
is $R^{o(1)}$ since $q\le R^C$. By \eqref{eq:scale}
and \eqref{eq:additive} the initial cost, up to factors
$R^{O_s(\xi)+o(1)}$, is $R^{s-\lambda/2}$ times the
normalized count
\begin{equation}\label{eq:cost}
 \frac1{R^s}\sum_{\mathbf t}
 \frac{\prod_i f_i g_i}{(H_N H_M)^s}
 \sum_{\substack{|h_i|\le H_N,\ |k_i|\le H_M\\
           f_i\mid h_i,\ g_i\mid k_i\\ A=B=0\bmod q'}}1 .
\end{equation}
The $k_i$ multiples pay all factors $g_i$.
Moreover the congruence for $B$ fixes $k_1/g_1$ modulo
$q'$ given the other $k_i$ since the coefficient is a unit.
It saves the exponent $\min(y,1-n_0)$ by \eqref{eq:Hbounds}.

If $y\le1-n_0$ ignore the congruence for $A$.
The multiples in $h_i$ pay $f_i$ except possibly at the
two joins of the paths. Each join costs $O(1+f_i/H_N)$,
and the product of these costs is $O(R^{o(1)})$ on average.
Indeed, drop the restrictions on labels and use the mean
gcd bound on the two disjoint pairs defining these $f_i$.
The total exponent is then at most
\[
            s-(\log_R q)/2-y/2\le -2su-\kappa/2
\]
before the small losses, by \eqref{eq:qsize}.

For $y>1-n_0$ apply Lemma~\ref{lem:det} with
\[
 H=H_N,\qquad b_0=2+n_0-\gamma+4\xi,\qquad
                   m=\min(s-2,\lfloor y/b_0\rfloor).
\]
The factor $(1+H_N/R)/H_N$ gives a saving in the exponent
of at least $1-\gamma$ per constrained index.
Each unconstrained join costs at most $R^{\gamma+O(\xi)}$
since $f_i\le2R$. These bounds are uniform for the free
indices so that the mean in the lemma applies.

When $m=s-2$, allow both join costs. The exponent after
adding $2su$ is at most, before the small losses,
\begin{align*}
 s-c/2-(s-2)(1-\gamma)-(1-n_0)+2\gamma+2su
    &=-1+s n_0/2+s(m_0-2v_0)\\
    &\le -1+2s v_0 .
\end{align*}
Indeed if $n_0>0$ then $m_0=2v_0$ and $n_0\le v_0$,
and otherwise $m_0\le4v_0$.

For $m<s-2$ start the constrained indices at a join,
so at most one join remains free if $m\ge1$.
Allow $e=1$ such cost in this case and $e=2$ if $m=0$.
Taking the better bound in Lemma~\ref{lem:det}, the saving is
\[
   m(1-\gamma)+
        \max\big(0,1-\gamma+y-(m+1)(2+n_0-\gamma)\big)
\]
up to $O_s(\xi)$ in the exponent. The maximum over $y$
of $y/2$ minus this saving occurs where the two entries
of the maximum agree. Its value is
$1/2+(m+1)n_0/2+m\gamma/2$. Thus the exponent plus $2su$
is at most
\begin{align*}
 &-1/2+(m+3)n_0/2+(m/2+e)\gamma-2s(v_0-u)\\
 &\qquad\le -1/2+s(n_0+\gamma)/2-2s(v_0-u)
                  \le -1/2+s v_0 .
\end{align*}
For the last inequality use $n_0+\gamma=|t-2u|$
and $u\le t\le4v_0$. Since $s\sigma\le1/2$ all these
bounds suffice with fixed gaps. This proves the required
estimate for $d_A>R^c$.

\section{Two kinds of paths of length two}\label{sec:paths}

We are left with $d_A\le R^c$. For each of the $R^{o(1)}$
possible values, retain
\begin{equation}\label{eq:small}
        A=0\bmod q',\qquad q'=q/d_A,\qquad
          \log_R q'\ge(s-2)(2+n_0)+\kappa .
\end{equation}
This uses \eqref{eq:qsize} and the choice of $c$.
Only the $\mathbf h$ frequencies are restricted by
\eqref{eq:small}. We can still sum over the full ranges
of the $k_i$ with $g_i\mid k_i$.
If we expand every path as in \eqref{eq:additive} and
bound the sum of absolute coefficients, we may be left
with too small a modulus for the moment we need.
We now retain two averages in this expansion.

\subsect{Which primes occur on two edges?}
Put
\begin{equation}\label{eq:rP}
   r_i=f_i/T_i,\qquad P_i=g_i/[T_i,T_{i+1}],\qquad
                     k_i=g_i l_i .
\end{equation}
For a prime $p$, the component centred at $n_i$ has
exactly two edges if $p$ divides $t_{i-1}$ and $t_{i+1}$
but not $t_i$. This is $p\mid r_i$.
At $m_i$ the prime must divide both $t_i$ and $t_{i+1}$
and neither $t_{i-1}$ nor $t_{i+2}$. This is $p\mid P_i$.
At $m_j$ also set
\begin{equation}\label{eq:remainingD}
 d_1=\frac{t_{j+1}}{[f_j,g_j]},\qquad
 d_2=\frac{t_j}{[f_{j+1},g_j]},\qquad
 D=d_1d_2,\qquad L=r_jr_{j+1},\qquad P=P_j .
\end{equation}
Here and below $D,L,P,d_1,d_2$ refer to the current vertex $m_j$.
The isolated primes on its two edges have products $d_1,d_2$.
We obtain the following relations by checking a prime in
$t_j$ or $t_{j+1}$, using squarefreeness,
\begin{equation}\label{eq:DL}
 \begin{split}
   t_{j+1}=g_j r_j d_1,\qquad t_j=g_j r_{j+1}d_2,\qquad
   DL=t_jt_{j+1}/g_j^2,\qquad &(D,L)=1,\\
        (r_j,r_{j+1})=(d_1,d_2)=1,\qquad
     P d_1 f_j\mid t_{j+1},\qquad &d_2 f_{j+1}\mid t_j .
 \end{split}
\end{equation}
In each divisibility the factors on the left are pairwise
coprime. In particular $P$ is disjoint from the prime
factors of $f_j$ and $d_1$.

The isolated edges incident to $m_j$ give $L_D(x l_j)$,
where
\begin{equation}\label{eq:multiplier}
        x\equiv\lambda_j h_j\bmod d_1,\qquad
        x\equiv\mu_j h_{j+1}\bmod d_2
\end{equation}
for units $\lambda_j,\mu_j$ fixed by the tuple, the classes
and $q$. They include $g_j$, coprime to $D$.
A nonunit multiplier gives zero identically.
We use the usual empty product convention, in particular
$L_1=1$, and take a single unit class for modulus one.

\subsect{Paths centred at \texorpdfstring{$n_i$}{n}}
For $p\mid r_i$ the endpoints are $m_{i-1},m_i$.
In the local transform at fixed $\mathbf h$, use the
three residue variables as indices as in \eqref{eq:additive}.
Normalize their absolute weights to have total mass one.
Writing the endpoint residues as $x_1,x_2$ and the middle
one as $y$, this measure is proportional to
\[
             |C_{p,a}(x_1,y) C_{p,b}(x_2,y)|.
\]
Both endpoint marginals are uniform on the units. Indeed
every row and column of $|C_{p,a}|$ on the units has sum
$2(p-2)/(p-1)$, and $p$ is odd.
The phases in $l_{i-1},l_i$ involve $x_1/p,x_2/p$ times
units, respectively, since $p\nmid g_{i-1}g_i$.
All other phases in this component can be taken in absolute
value after summing the $l$ variables.

Combining by the Chinese remainder theorem gives a pair of
translations with denominator $r_i$, each uniform on the units.
The pair need not be independent. Pairs for different $i$ are
independent in this product measure, even if a prime occurs
in more than one component, since the components then use
disjoint residue variables. The mass removed in normalizing
is already included in \eqref{eq:additive}.

\subsect{Paths centred at \texorpdfstring{$m_i$}{m}}
For $p\mid P_i$ the endpoints are $n_i,n_{i+1}$. Sum over
both of their residues first. For $p\nmid y$ use
\[
 \sum_{x\bmod p}C_{p,a}(x,y)e_p(\lambda h x)
       =V_p(a\lambda h,y),\qquad
 V_p(h,y)=\ind_{p\nmid h}\left(e_p(h/y)+\frac1{p-1}\right)
\]
for a unit $\lambda$. The local transform after extracting
$p^{-3/2}$ per edge and the factor $p$ from $g_i$ becomes
\begin{equation}\label{eq:twoedge}
 \frac1p\st_{y\bmod p} V_p(a'h_i,y)
                V_p(b'h_{i+1},y)e_p(c'l_i y)
\end{equation}
for fixed units $a',b',c'$. Indeed the degree two vertex
gives the variable $k_i/p=(g_i/p)l_i$ in its local phase.
The original residue average after summing the lifts has
normalization $p^{-3}$, accounting for the remaining $1/p$.
Combine \eqref{eq:twoedge} for $p\mid P_i$ and permute the
units so the phase is $e_{P_i}(z l_i)$. Denote the two
products of $V_p$ after these permutations by
$V_i^*(h_i,z)$ and $V_i'(h_{i+1},z)$, bounded by $R^{o(1)}$.
These marked functions are distinct from the period $V_i$.

\subsect{The sum at a vertex}
Keep $\mathbf h$ and the tuple fixed. Write
\[
 H=\frac{t_jt_{j+1}}{g_j K_M},\qquad
 G_{x}^{\,0}(\theta)=\frac1{H_j}
          \sum_{|l|\le H_j}\widehat{\psi^2}(l/H)
                                   L_D(xl)e(l\theta).
\]
Here $H_j=H_M/g_j$ is the truncation in \eqref{eq:H}.
For $m_j$ the sum, including \eqref{eq:twoedge}, is then
\begin{equation}\label{eq:Bj}
 B_j(\theta)=\frac1P\st_{z\bmod P}
       V_j^*(h_j,z)V_j'(h_{j+1},z)G_x^{\,0}(\theta+z/P).
\end{equation}
For its argument take the sum of three terms,
\begin{itemize}
\item the fixed twist from any remaining paths or cycle
in \eqref{eq:additive}, for a chosen term in that expansion,
\item $c_j\ov w/q$ with $w\ov w\equiv1\bmod q$ and
$c_j=g_j b_j b_{j+1}/(t_jt_{j+1})\bmod q$, a unit,
\item the translations at this vertex from the paths with
denominators $r_j,r_{j+1}$.
\end{itemize}
The first term may depend on all of $\mathbf h$ but is
independent of $w$ and of the last pair of translations.
Write $\theta_j$ for the sum of the first two terms.

After summing in the $l_i$, take absolute values and average
over the random translations, denoting their sum at $m_j$
by $\tau_j$. Then
\begin{equation}\label{eq:odd}
 \mathbb E\prod_j |B_j(\theta_j+\tau_j)|
   \ll R^{o(1)}\prod_j Q_j(\theta_j),\qquad
 Q_j(\theta)^2=\frac1L\sum_{a\bmod L}|B_j(\theta+a/L)|^2 .
\end{equation}
Indeed, use Cauchy--Schwarz between the odd and even indices.
Within either group the variables are independent, since
a pair of translations occurs at neighbouring vertices
and $s$ is even. Each $\tau_j$ is uniform on the units of
denominator $L$ by \eqref{eq:DL}. Extending the nonnegative
sum of squares to all residues costs at most $L/\varphi(L)$.
This proves \eqref{eq:odd}. The normalizations $H_i/H_M$
in the $l_i$ sums cancel the factors $g_i$ in
\eqref{eq:additive}. Both choices of the saving
\eqref{eq:triples} starting at $j-1$ or $j$ are available,
since no path of length two was used for that saving.

\section{A weighted moment on the cycle}\label{sec:weight}

We continue with \eqref{eq:small}. Set
\[
  \alpha_j=\log_R g_j,\qquad
  h=1+t-\alpha_j,\qquad
  A_j=(3-2/k)(1-\alpha_j)+(s-1)t,\qquad k=s/2 .
\]
Thus $H=R^{h+O(\xi)}$ in the sum at $m_j$.
We first pass from a product over all vertices to a moment
at a single one. This order of operations allows us to choose
the two free frequencies after the other twists have disappeared.

\subsect{Weights before averaging}
Use
\begin{equation}\label{eq:weights}
 2\omega_j=\alpha_{j-2}+\alpha_{j-1}+\alpha_{j+1}+\alpha_{j+2},
 \qquad B_j^*=A_j+\alpha_j+\omega_j,\qquad
 B_*=\frac1s\sum_j B_j^* .
\end{equation}
By the arithmetic--geometric mean inequality applied to
$R^{B_j^*} Q_j(\theta_j)^s$,
\begin{equation}\label{eq:ag}
 \prod_j Q_j(\theta_j)\le\frac{R^{-B_*}}s
                        \sum_j R^{B_j^*}Q_j(\theta_j)^s,\qquad
        B_*\ge 3-2/k+(s-1)t .
\end{equation}
Indeed $\sum_j\omega_j=2\sum_j\alpha_j$.

Take the term indexed by $j$. When averaging over $w$
with normalization $1/q$, enlarge the sum of the nonnegative
$Q_j(\theta_j)^s$ to the entire grid after the permutation
$w\mapsto c_j\ov w$ on units.
The grid mean equals $\int_\T Q_j(\theta)^s\dd\theta$.
In fact $Q_j^s$ is a trigonometric polynomial of degree
at most $sH_j<q$. The integral is independent of every
fixed twist in $\theta_j$. At this point we may replace
$G_x^{\,0}$ by $G_x$ in \eqref{eq:Bj}, using
$W=\widehat{\psi^2}$ and $K=L_D$ in Section~\ref{sec:dual}.
Indeed $H/H_j\ll R^{-2\xi}$, and after the bounded change
of normalization rapid decay gives an error smaller than
any fixed negative power of $R$. All remaining sums and
weights have polynomial size. Use $Q_j$ also for this
modified expression. Now its integral only depends on the
tuple and on $h_j,h_{j+1}$.

\subsect{One orthogonality relation}
For fixed $x,h_{j+1}$ regard $h_j\bmod P$ in
\eqref{eq:Bj} as a separate variable. Denote by
$\mathbb E_{h_j\bmod P}$ its uniform average.
Put
\[
           J_x(\theta)=\frac1L\sum_{a\bmod L}|G_x(\theta+a/L)|^2 .
\]
We have
\begin{equation}\label{eq:avar}
 \mathbb E_{h_j\bmod P} Q_j(\theta)^{2k}
    \ll \frac{R^{o(1)}}P\,
            \frac1P\sum_{z\bmod P}J_x(\theta+z/P)^k .
\end{equation}
To see this consider the matrix with entries $V_j^*(h,z)$
indexed by $h\bmod P$ and units $z\bmod P$.
After permuting the columns, each local matrix is the
Fourier matrix on $\F_p$, restricted to nonzero columns,
with the mean of each row subtracted. Indeed the mean of
$e_p(h a)$ over $a\ne0$ is $-1/(p-1)$ for $h\ne0$
and one for $h=0$. Hence for any vector $f$ on these columns,
with mean $\mu$, the squared norm of its image is exactly
\[
          p\sum_{a\ne0}|f(a)-\mu|^2
             =p\left(\sum_{a\ne0}|f(a)|^2-(p-1)|\mu|^2\right).
\]
This is Parseval applied after subtracting the mean of $f$.
The tensor product therefore has norm at most $\sqrt P$.
With the two factors $1/P$ from squaring \eqref{eq:Bj}
and one from averaging in $h_j$ this gives
\[
 \mathbb E_{h_j\bmod P} Q_j^2
       \ll \frac{R^{o(1)}}P
                \left(\frac1P\sum_{z\bmod P}J_x(\theta+z/P)\right).
\]
For each of the other $k-1$ squares Cauchy--Schwarz in $z$
gives the bound on the right without the saving $1/P$,
uniformly in $h_j$. Convexity now proves \eqref{eq:avar}.

\subsect{Averaging the two free numerators}
Put $H'=\max(H_N,R)$. We claim
\begin{equation}\label{eq:ends}
 \frac{f_j f_{j+1}}{(H')^2}
  \sum_{\substack{|h_j|,|h_{j+1}|\le H'\\
                  f_j\mid h_j,\ f_{j+1}\mid h_{j+1}}}
         \int_\T Q_j(\theta)^s\dd\theta
          \ll \frac{R^{-A_j+O_s(\xi)+o(1)}}P .
\end{equation}
The two sums can supply the average in \eqref{eq:avar} and
the mean over $x$ needed for Theorem~\ref{th:moment}.
Indeed $P d_1 f_j\le 2R$ by \eqref{eq:DL}, so among the
multiples of $f_j$ at most $O(H'/(P d_1 f_j))$ lie in
each class modulo $P d_1$. For fixed $h_{j+1}$ apply
\eqref{eq:avar} at each value of $h_j\bmod d_1$.
The bound is independent of $h_{j+1}\bmod P$ once $x$
is fixed. Similarly each class modulo $d_2$ contains
$O(H'/(d_2 f_{j+1}))$ allowed $h_{j+1}$. By
\eqref{eq:multiplier} nonunits give zero. After integration
the translates $z/P$ disappear, so the left side of
\eqref{eq:ends} is bounded by
\[
          \frac{R^{o(1)}}P\cdot
                 \frac1D\st_{x\bmod D}\int_\T J_x(\theta)^k\dd\theta .
\]

First suppose $H\le D$. By convexity in the translates $a/L$
we can use Theorem~\ref{th:moment}. We have
$D\le4R^{2-2\alpha_j}$ from \eqref{eq:DL}, so
$H\ge D^{1/2-1/(2k)}$ with room to spare.
In the first range the saving in the exponent, up to $O_s(\xi)$,
is at least
\[
    (2k-1)h-2(k-2+1/k)(1-\alpha_j)=A_j .
\]
In the second range the bound is $H^{-k}R^{o(1)}$.

When $H>D$, retain the translations by $a/L$. By
\eqref{eq:dual}, $|G_x|\ll D^{-1/2}R^{o(1)}$
and its support lies within distance $O(1/H)$ of the
grid with denominator $D$. This holds also for $D=1$ by
Poisson summation. Since $(D,L)=1$, the residues $Da\bmod L$
run over all classes, so the proportion of contributing
translations is $O(D/H+1/L)$. Hence
\[
                  J_x(\theta)\ll R^{o(1)}
                             \left(H^{-1}+(DL)^{-1}\right).
\]
Here $DL/H=K_M/g_j\gg1$ since $t+\alpha_j<1$ with a fixed
gap. Thus we again obtain $H^{-k}R^{o(1)}$ for the moment.
Finally
\[
     kh-A_j=(k-3+2/k)(1-\alpha_j)-(k-1)t>0
\]
with a fixed gap for either row, by
$\alpha_j\le4\sigma+\xi$ and $t\le4\sigma$.
This proves \eqref{eq:ends}.

\subsect{Using the weights}
We assemble the estimates, keeping the factors which
depend on the tuple. Take absolute values of the smooth
weights in $\mathbf h$. We have already summed in
$\mathbf k$ before using \eqref{eq:odd} and \eqref{eq:ag}.
After the grid average we may enlarge the ranges of all
$h_i$ to $|h_i|\le H'$ in nonnegative sums with the
congruence \eqref{eq:small}. The change of normalization
costs $(H'/H_N)^s\ll R^{s\gamma+O_s(\xi)}$.
For the term indexed by $j$ rotate indices so that $j=s$.
We leave $h_s,h_1$ free. The other $s-2$ indices must
achieve a target in Lemma~\ref{lem:det}, so we may count
them using $\cM_{s-2}$ for $H=H'$,
$b_0=2+n_0+4\xi$. The hypotheses follow from
\eqref{eq:small} for $\xi$ small enough.
This maximum can be used before summing in the two free
indices in \eqref{eq:ends}.

To see precisely what remains, for one choice of $d_A$
and $j=s$ use \eqref{eq:scale}, \eqref{eq:additive},
\eqref{eq:triples}, \eqref{eq:ag} and \eqref{eq:ends}.
We have the following bound up to $R^{O_s(\xi)+o(1)}$,
\begin{equation}\label{eq:assemble}
 \frac{R^{s+s\gamma}}{R^s}\sum_{\mathbf t}
   R^{-B_*}
   \frac{\cM_{s-2}(\mathbf t)}{(H')^{s-2}}
      \Big(\prod_{i=2}^{s-1}f_i\Big)
   \frac{R^{\alpha_s+\omega_s}}
        {P_s T_s T_1\max(T_2,T_{s-1})}.
\end{equation}
The $R^s$ in the denominator is the trace weight.
The $g_i$ in \eqref{eq:additive} cancel against the
truncation lengths as in Section~\ref{sec:paths}.
The two free $f_i$ are included in \eqref{eq:ends}, and
$R^{A_s}$ is cancelled by its moment bound. The maximum
in the denominator takes the better of the two allowed
blocks of three triples, before using any count of labels.

Since $P_s T_s T_1\ge g_s=R^{\alpha_s}$, the last fraction
is at most
\[
  \frac{\sqrt{g_1 g_2 g_{s-1}g_{s-2}}}{\max(T_2,T_{s-1})}
  \le \frac12\left(\frac{g_1g_2}{T_2}
                +\frac{g_{s-1}g_{s-2}}{T_{s-1}}\right).
\]
Thus \eqref{eq:weighted} and its reverse apply. We have
$H'=R^{1+n_0+O(\xi)}$, giving the saving
\[
    \frac{(1+H'/R)^{s-3}}{(H')^{s-2}}
                   \ll R^{-(s-2)-n_0+O_s(\xi)}.
\]
Using the lower bound for $B_*$ from \eqref{eq:ag}
in \eqref{eq:assemble}, it suffices for \eqref{eq:tracegoal}
that
\begin{equation}\label{eq:finalgap}
          1-2/k+(s-1)t-sm_0+n_0>0
\end{equation}
with a fixed gap. For $t\le2u$ the left side is minimized
at $t=u$ and equals $1-2/k-su$ there. For $t\ge2u$
it is $1-2/k-t$. Both suffice since
$s\sigma=1-2/k$ for our two rows and $v_0\le\sigma-\kappa$.
Choose $\xi$ small enough for all fixed gaps, then $\zeta$
as above. Summing over the bounded number of positions and
the $R^{o(1)}$ possible conductors proves \eqref{eq:tracegoal}.
This completes the proof of Proposition~\ref{prop:centre}.

\section{Returning to primes}\label{sec:primes}

We prove Theorem~\ref{th:family}. Write $\cL=\log X$.
For a specified reduced class and its projections put
\[
 I_v(n)=\ind_{n\equiv a\bmod v},\qquad
 J_v(n)=\frac{\ind_{(n,v)=1}}{\varphi(v)},\qquad
 \Delta_v=I_v-J_v.
\]
For a finitely supported sequence $g$ write
$\cE(g;v)=\max_{(a,v)=1}\abs{\sum_n g(n)\Delta_v(n)}$.
All fixed logarithmic losses will be absorbed by first
asking for larger savings. Each modulus in the family
is assigned just one factorisation as in Theorem~\ref{th:family}.

\subsect{Products and endpoints}
Start with $\Lambda$. The classical Bombieri--Vinogradov
theorem handles $\ell\le\sqrt X\,\cL^{-B_1}$ with $B_1$
sufficiently large. The change from $\sum_{n\le y}\Lambda(n)/\varphi(\ell)$
to the mean with $J_\ell$ costs at most
$O(\cL\tau(\ell)/\varphi(\ell))$ per modulus, by summing
prime powers at the primes dividing $\ell$.
For the remaining moduli move $y$ to a grid of spacing
$X\cL^{-B_2}$ and remove the initial segment up to this
spacing. The total cost is
\[
 \ll\cL\sum_{\ell\le Y}
             \left(\frac{X\cL^{-B_2}}{\varphi(\ell)}+1\right)
                    \ll X\cL^{2-B_2}+Y\cL.
\]
Take $B_2>A+5$ and sum over grid points.

Use the product reduction of \cite[\S7]{Bal} as in
\cite[\S11]{Div}. We specify the inputs and the ranges
needed here. Heath-Brown's identity \cite{HB} on $n\le X$ is
\[
 \Lambda=\sum_{j=1}^6(-1)^{j-1}\binom6j
            \mu_{\le X^{1/6}}^{*j}*1^{*(j-1)}*\log ,
\]
where $*$ denotes Dirichlet convolution, $1$ the constant
sequence and $\mu_{\le Z}(n)=\mu(n)\ind_{n\le Z}$.
In fact $\Lambda*1=\log$ and
$(\ind_{\{1\}}-\mu_{\le X^{1/6}}*1)^{*6}$ vanishes on this range.
Take nonnegative smooth partitions of relative width
$O(\cL^{-B_3})$ as in \cite[(7.1)--(7.2)]{Bal}, retaining
the sharp upper limits on the M\"obius variables. Divide the
logarithmic weight by $\cL$. Each free variable has a weight
in scale coordinates supported on $[1,2]$ with derivative
bounds $\norm{\psi^{(j)}}_\infty\ll((j+1)\cL)^{Cj}$
for some fixed $C$. These bounds follow by taking differences
of dilations of a smooth cutoff of Gevrey order two.
For example integrate the normalized bump
$\exp(-1/(t(1-t)))$ on $0<t<1$, extended by zero.
On complex discs of radius a small multiple of
$\min(t,1-t)$ the exponential is bounded by
$\exp(-c/\min(t,1-t))$ for some $c>0$, so Cauchy's
formula gives the required derivative bounds after scaling.
Use transition width $\cL^{-B_3}$ and successive dilation
ratio $1+\cL^{-B_3}$, extending past the endpoints
before discarding boxes empty of integers.

Discard the boxes meeting a boundary on the product.
Their combined absolute weight per integer is
$O(\cL\tau(n)^{12})$ on intervals of relative width
$O(\cL^{-B_3})$. By \cite[Lemma~10.9]{May} with shift zero,
their cost summed over $\ell\le X^{0.51}$ is
$O(X\cL^{C'-B_3})$ per endpoint, for $C'$ independent of
$B_3$. Indeed the containing intervals may have lengths
at least $X^{0.99}$, and
$\sum_{\ell\le Y}\tau(\ell)^C/\ell\ll\cL^{O_C(1)}$.
Take $B_3$ sufficiently large in terms of $A,B_2$.

There are only $\cL^{O(1)}$ remaining boxes.
Let $x$ be the product of the scales of one box, so that
$X\cL^{-O(1)}\le x\ll X$. As in \cite[\S7]{Bal}, factors
supported only at one are absorbed as scalars with scale one.
We take starting points for which each nonconstant group
of combined scale $N$ lies in $n\sim N$. All scale
exponents are nonnegative. The coefficients of every
group are bounded by a fixed power of $\tau$ up to constants.
Use $a_n,b_m$ for the two sequences in a grouping, reserving
$\alpha$ and $\beta$ for exponents.
When $N\ge x^{0.39}$ we use the Siegel--Walfisz condition
\begin{equation}\label{eq:SW}
 \abs{\sum_{\substack{n\sim N\\(n,h)=1}}a_n\Delta_v(n)}
     \ll_D \tau(h)^{C_1}N\cL^{-D}
     \qquad(h,v\ge1,\ (a,v)=1)
\end{equation}
for every $D>0$, with $C_1$ fixed. We recall the argument of
\cite[(7.3)]{Bal} for this slightly wider range. In each group one variable has scale
at least $x^{0.03}$, since there are at most twelve.
The estimate follows by fixing all the others, using
Siegel--Walfisz for $\mu$ or elementary counting for a free
variable, with the auxiliary coprimality included. More explicitly, large
$v$ beyond a sufficiently large power of $\cL$ are covered
by Cauchy--Schwarz and the second moment bound for a
divisor power. For smaller $v$, on a free variable of
scale $Z$ exclude primes of $h$ by inclusion--exclusion
at cost $O(\tau(h)\cL^{O(1)})$ in the error. On a
M\"obius variable use
\[
  \mu(n)\ind_{(n,h)=1}=(\mu*\ind_{\{d:\ d\mid h^\infty\}})(n).
\]
Here $d\mid h^\infty$ means all its prime factors divide $h$.
For $d\le\sqrt Z$ use Siegel--Walfisz for $\mu$ on the
scale $Z/d$ with partial summation, retaining any sharp
cutoff. For larger $d$ use
$\sum_{d\mid h^\infty,\, d>\sqrt Z}d^{-1}
 \le Z^{-1/4}\prod_{p\mid h}(1-p^{-1/2})^{-1}\le Z^{-1/4}\tau(h)^2$.
The same product bounds the full harmonic sum.
The remaining variables contribute at most
$O((N/Z)\cL^{O(1)})$.

For $NM=x$, $x^{0.39}\le N,M\le x^{0.61}$ and two such
groups put $g_h(n)=(a*b)(n)\ind_{(n,h)=1}$.
For every fixed $\sigma>0$ the argument of
\cite[(7.4)]{Bal} gives
\begin{equation}\label{eq:below}
       \sum_{v\le x^{1/2-\sigma}}\cE(g_h;v)
               \ll_{D,\sigma} \tau(h)^{C_2} x\cL^{-D}
\end{equation}
with $C_2$ fixed independently of $D$. To recall the
uniformity in $h$, write each modulus as $er$ with $r>1$
the conductor of a nonprincipal character in the
discrepancy. The two sequences then carry coprimality
to $eh$. For small $r$ use \eqref{eq:SW} with this
auxiliary integer. For $r\sim T$ above a sufficiently
large power of $\cL$, the multiplicative large sieve
\cite[Chapter~7]{IK} and Cauchy--Schwarz give, for each
$e$ and before the factor $1/\varphi(e)$,
\[
   \ll\cL^{O(1)}\left(T\sqrt x+x/T+\sqrt{xN}+\sqrt{xM}\right).
\]
Here the character expansion costs at most
$1/(\varphi(e)\varphi(r))$ per character. This proves
\eqref{eq:below} after summing over $e$ and $T$.

\subsect{The unbalanced estimate used in the proof}
For modulus factors $q\sim Q,r\sim R$ put
$QR=x^{1/2+\delta'}$, $\delta_+=\max(\delta',0)$.
We divide the selected factors and their products or
complements into dyadic intervals as needed. Hence
$-o(1)\le\delta'\le\delta+o(1)$ and
$QR\ge\sqrt x\,(\log x)^{-C}$ for fixed $C$.
The exponents in base $x$ of dyadic representatives
differ by $o(1)$ from those in base $X$ of the factors.

For the full range of $j$ we use
\cite[Proposition~2.1 and (2.4)--(2.5)]{Div}
in the following form. We give a separate argument below
for the family with $j=1$. Suppose $N=x^{1/2-\beta}$,
$M=x^{1/2+\beta}$ with $0\le\beta\le0.11$ and the
coefficients as above. Write $\rho=\log_x R\le0.14$.
Require a divisor $G$ of $q$ of exponent $g$ and divisors
$L_1,L_2,L_3$ of $r$ of exponents $e_1,e_2,e_3$.
They may equal one or repeat. With fixed gaps in
\begin{equation}\label{eq:away}
 \begin{split}
    g+e_1+e_2+e_3+3\delta_+ &<\beta<\rho-3\delta_+,\\
             5(\rho-1/10+3\delta_+)&<g+2e_1+e_2+e_3 ,
 \end{split}
\end{equation}
the sum of $\cE(a*b;qr)$ over these pairs is
$\ll_D x\cL^{-D}$ for all $D>0$. Indeed $R$ is smaller than $Q$ by a power, and the two
parameters $Z,K$ of that proposition satisfy
$Z=x^{2\delta_+}$ and $K=x^{\rho-\beta-\delta'}$.
Substitution gives \eqref{eq:away}, allowing $o(1)$
changes since $\delta_+-\delta'=o(1)$.
Only the bilinear proposition is used here. Its level
assumption $QR\le x^{0.51}$ holds throughout.

\subsect{Where to cut the products}
Put $b=2/5-2\delta/5$. Suppose a subproduct of the scales
has exponent in $[b,1-b]$. Take this group and its complement,
writing the shorter length as $x^{1/2-\beta}$. In particular
$0\le\beta\le1/10+2\delta/5$.
Fix a sufficiently small $\varepsilon_0>0$ depending on
$\delta,\eta$, to be chosen after the constants in
Proposition~\ref{prop:centre}. For
$\beta\ge3\delta+\varepsilon_0$ use \eqref{eq:away}
with the following choices, all with $G=1$.
In the second row take $L_i=V$ for $i\le j$ and $L_i=1$
otherwise. In the first row all $L_i=1$.
The intervals displayed are valid up to shrinking by a
sufficiently small fixed amount.
\begin{equation}\label{eq:choices}
\begin{array}{c|c|c}
 r &\text{lower endpoint for }\beta&\text{upper endpoint for }\beta\\ \hline
 W  & 3\delta   & w-3\delta\\
 VW & jv+3\delta & v+w-3\delta
\end{array}
\end{equation}
Indeed, for $r=W$ the second line of \eqref{eq:away} holds
by $w<1/10-3\delta$ with a gap. For $r=VW$ it requires
$5(v+w-1/10+3\delta)<(j+1)v$, precisely the last
inequality of \eqref{eq:range}. The intervals overlap
by $w>jv+6\delta$. Their last endpoint exceeds
$1/10+2\delta/5$ by a fixed amount by the first line of
\eqref{eq:range}. This proves the required coverage.
Figure~\ref{fig:coverage} shows why allowing the second use
of $V$ can help. For the indicated pair the upper bound on
$w$ with $j=1$ would be $0.08245$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.105cm,y=0.77cm,
  every node/.style={font=\small},line cap=round]
\draw[->] (0,0)--(110,0) node[right] {$10^3\beta$};
\foreach \x in {0,20,40,60,80,100}
  \draw (\x,0.07)--(\x,-0.07) node[below] {$\x$};
\draw[gray,dashed] (100.5,0)--(100.5,3.55)
  node[above,text=black] {$100.5$};
\draw[ink,very thick] (0,3)--(3.75,3);
\draw[ink,very thick] (3.75,2)--(80.25,2);
\draw[ink,very thick] (49.75,1)--(103.25,1);
\foreach \x/\y in {3.75/2,80.25/2,49.75/1,103.25/1}
 \draw[ink,fill=white] (\x,\y) circle[radius=2pt]
                         node[above,text=black,fill=white,inner sep=1.5pt,yshift=2pt] {$\x$};
\foreach \y/\t in {3/V,2/W,1/VW}
  \node[left] at (-2,\y) {$\t$};
\fill[ink] (0,3) circle[radius=2pt];
\fill[ink] (3.75,3) circle[radius=2pt];
\node[right] at (5,3) {central estimate};
\end{tikzpicture}
\caption{Ranges for $\delta=0.00125$, $v=0.023$, $w=0.084$
and $j=2$. The dashed line marks the largest $\beta$ needed.
The central estimate extends a fixed amount past $3\delta$,
so the open intervals may be shortened at both ends.}\label{fig:coverage}
\end{figure}

\subsect{Using only Maynard's estimates away from the centre}
For $j=1$ the same two intervals in \eqref{eq:choices}
follow directly from \cite[Propositions~5.1 and 5.2]{May}.
The first uses $R\asymp W$,
$6\delta<w<1/10-3\delta$ with gaps and
$3\delta<\beta<w-3\delta$ with gaps. In the second take
$Q_2\asymp V$, $Q_3\asymp W$, $Q_1\asymp\ell/(VW)$
on dyadic ranges. The required inequalities in exponents,
with fixed gaps to absorb the small powers there, follow from
\[
  v+6\delta<w<1/10-3\delta-3v/5,\qquad
  v+3\delta<\beta<v+w-3\delta,
\]
except for the additional lower bound on $N$,
\[
      1/2-\beta>v+w+1/4+13\delta/2.
\]
This holds with a fixed gap since
$v+w<1/10+2v/5<0.116$ by \eqref{eq:rows}, while
$1/2-\beta\ge b>0.399$ and $\delta<1/514$.
As before the actual excess on each dyadic range is at most
$\delta+o(1)$. Thus the $j=1$ case, including the full
open range for $\delta$, has a proof independent of the
bilinear proposition of \cite{Div}.

\subsect{The central range}
For $0\le\beta\le3\delta+\varepsilon_0$ use only the divisor
$V$ and \eqref{eq:rows}. Set $N=x^{1/2+\beta}$ and
$M=x^{1/2-\beta}$, taking $N$ to be the longer length.
Discard moduli for which the powerful part
$\prod_{p^a\parallel\ell,\,a\ge2}p^a$ exceeds $x^{\varepsilon_0}$.
They have proportion $O(x^{-\varepsilon_0/2})$ on each
dyadic interval, since there are $O(\sqrt H)$ powerful
integers up to $H$ by the representation $i^2 j^3$, and
we can sum their reciprocals. The trivial discrepancy bound
$x^{o(1)}(x/\ell+1)$ therefore suffices.

Let $T$ be the product of those primes of $V$ which divide
$\ell$ just once. Then $\ell=qT$ with $(q,T)=1$,
$T$ is squarefree and $\log_x T=v+O(\varepsilon_0)+o(1)$.
Expand $I_p=J_p+(I_p-J_p)$ at $p\mid T$ to get, at the
product $mn$,
\begin{equation}\label{eq:peel}
        \Delta_{qT}=J_T\Delta_q+
                    \sum_{\substack{rh=T\\r>1}}J_h I_q C_r ,
\end{equation}
where $C_r$ is as in \eqref{eq:kernel}. The residue class
at each divisor is the projection of the chosen one.
Since $v>16\delta$ with a fixed gap we have
$q\le x^{1/2-\varepsilon_0}$, so \eqref{eq:below} treats
the first term with auxiliary integer $T$ and weight
$1/\varphi(T)$. For $qr<x^{1/2-\varepsilon_0}$ use
\[
                   I_q C_r=\sum_{il=r}\mu(i)J_i\Delta_{ql}
\]
by cancellation of the subtracted means for $r>1$.
For fixed $h,i$ the modulus $ql$ determines the original
modulus $\ell=hiql$ and hence its assignment. Use
\eqref{eq:below} with auxiliary integer $hi$ and sum with
$\sum_{h,i\le X}\tau(hi)^{C_2}/\varphi(hi)\ll\cL^{O(1)}$.
This also bounds the analogous sum with $T$.

It remains to consider $qr\ge x^{1/2-\varepsilon_0}$.
Fix $h$ and use dyadic ranges $q\sim Q,r\sim R$.
Put $\lambda=\log_x(QRh)-1/2$, $z=\log_x h$ and
$b_1=\log_x R$. Then
\[
 -o(1)\le\lambda\le\delta+o(1),\quad
 0\le z\le\lambda+\varepsilon_0+o(1),\quad
 b_1=v-z+O(\varepsilon_0)+o(1).
\]
In particular $b_1$ is bounded below by a positive constant
depending on $\delta$. Take
\[
        u=\frac{\max(0,\lambda-z)}{b_1},\qquad
        t=u+\frac{\beta}{b_1},\qquad v_0=\max(u,t/4).
\]
The exponents in base $R$ of $N/q,M/q$ are
$1+t-2u,1-t$ up to $O_\delta(\varepsilon_0)+o(1)$.
The loss in $b_1$ from removing $h$ is offset by the drop
in level. Indeed
\begin{equation}\label{eq:loss}
 v_0\le\frac{\delta-z/4}{v-z}+O_\delta(\varepsilon_0)+o(1)
      \le\frac\delta v+O_\delta(\varepsilon_0)+o(1)
\end{equation}
since $v>4\delta$. For the condition on $q$ we have,
up to $O_\delta(\varepsilon_0)+o(1)$,
\begin{align*}
 \log_x q-(2s+4s v_0)b_1
    &\ge 1/2+\lambda-v-2s(v-z)-s(\lambda-z+3\delta)\\
    &\ge 1/2-(2s+1)v-(4s-1)\delta .
\end{align*}
Here $4v_0 b_1$ is at most $\lambda-z+3\delta$ up to
the stated errors, for either entry in the maximum.
Thus \eqref{eq:rows} supplies \eqref{eq:qsize} with
a fixed $\kappa>0$ and $C$ depending on $\delta,\eta$
for all sufficiently small $\varepsilon_0$. With these
constants fixed choose $\varepsilon_0$ small enough also
for \eqref{eq:lengths}. The choices of row and subdivisions
may be made separately since there are only logarithmically
many possibilities, up to fixed powers.

For each $h,q$ insert the coprimality from $J_h$
in the two sequences separately. Each $r$ determines
$\ell$ and can carry its own pair of classes and a phase
removing the absolute value. Apply Proposition~\ref{prop:centre}
with variable label $r$, rescaling the sequences at cost
$x^{o(1)}$. Summing over $q$ and then $h$ with weight
$1/\varphi(h)$ gives a power saving over $x$ since
\[
     Q\sqrt{x} R^{1-u}\le x,\qquad
          R\ge x^{\delta},\qquad
             \sum_{h\le X}\varphi(h)^{-1}\ll\cL .
\]
This handles every box with a subproduct in $[b,1-b]$.

\subsect{Three smooth variables}
Suppose no subproduct has exponent in $[b,1-b]$.
If one exponent exceeds $1-b$, the variable is free of
a M\"obius weight. Holding the others fixed, elementary
counting and partial summation give discrepancy
$\ll\cL^{O(1)}$ on this variable. Indeed if the product
of the other variables is a nonunit both terms vanish,
and counting the units for the main term costs
$O(\tau(\ell)/\varphi(\ell))=O(1)$ in the error.
This gives a total $\ll x^{b+o(1)}$ per modulus.

Otherwise all exponents are below $b$. Write $m$ for the
sum of those at most $1-2b$, and $z_i$ for the remaining
exponents. Adding the small ones in succession, starting
at zero or at any $z_i$, cannot jump across $[b,1-b]$.
Hence $m<b$ and $m+z_i<b$. Every two of the $z_i$ have
sum greater than $2-4b\ge b$ and therefore greater than
$1-b$. There must be exactly three. Four would have sum
greater than one, and two or fewer give total less than
$2b$ including $m$. Summing the three bounds $m+z_i<b$
gives
\[
           1+2m<3b,\qquad m<1/10-3\delta/5 .
\]
Each of these three variables is free since its scale
exceeds $x^{1-2b}>X^{1/6}$.
Use \cite[Proposition~5.4]{May} with their three smooth
weights and the divisor-bounded convolution on the
complementary group. A scalar at one may use scale $3/4$.
Take $r=VW$ of exponent $\rho=v+w+o(1)$ and $q=\ell/r$.
The bound needed on $m$ is
\[
      m<\min\left(\rho-4\delta',\
                  (1/2+\delta'-\rho)/2-2\delta'\right)
\]
with a fixed gap for logarithms. The first entry exceeds
$1/10-3\delta/5$ with a gap by \eqref{eq:range}.
The second exceeds $1/10$ with a gap since $\rho\le0.14+o(1)$.
Take the saving parameter in that proposition large enough
also for the derivative bounds and the divisor weight.
This proves the required estimate for the remaining boxes.

\subsect{Prime powers}
Summing over the subdivisions, restoring the weights
and the grid proves \eqref{eq:prime} for $\Lambda$.
For $k=2,3$ a reduced class has at most
$(2k)^{1+\omega(\ell)}=X^{o(1)}$ $k$-th roots modulo
$\ell$ by the unit groups at prime powers, where
$\omega$ counts the distinct prime divisors.
Thus the contribution of squares and cubes in the summed
discrepancies, including the means, is
$O((\sqrt X+Y)X^{o(1)})$.
For $k\ge4$ even the trivial bound $O(YX^{1/4}\cL^2)$
suffices. Partial summation over the remaining weighted
primes preserves the two maxima. This completes the proof
of Theorem~\ref{th:family}.

\section{Counting moduli by their divisors}\label{sec:density}

We prove Theorem~\ref{th:density}. First take $v$ just
above $18\delta$. Since $\delta<1/514$, we have
$13v+23\delta<1/2$ for such $v$. With $j=1$ the interval
\[
  \max\big(1/10+17\delta/5-v,\,v+6\delta\big)
           < w < 1/10-3\delta-3v/5
\]
is nonempty, by $2v/5>32\delta/5$ and $8v/5+9\delta<1/10$.
Also $v+w<0.14$. We may take disjoint fixed intervals
of positive length for $v$ and $w$ with positive margins
in these inequalities. Use prime divisors $V,W$ in them.
The proportion of integers in $(cY,Y]$ divisible by $VW$
is $1/(VW)+O_c(1/Y)$. The total error is $o(1)$ and the main
term sums to a positive constant up to $o(1)$ by Mertens'
theorem. The multiplicity per integer is bounded since both
intervals are bounded away from zero. This proves positivity.

For explicit proportions we allow many more choices of $V,W$.
As in the counts in \cite{Div,Trees}, a new choice
increases a divisor count, but may occur
mostly on integers we already counted. We will use the
mixed second moments to account for the overlaps.
All the expectations below refer to the uniform probability
measure on the integers in $(cY,Y]$.

\subsect{A weighted count}
Use units of $10^{-6}$ for the exponents and write
$d=10^6\delta$. Choose a finite list of closed rectangles
with integer endpoints in the coordinates $(10^6 v,10^6 w)$
satisfying \eqref{eq:rows} and \eqref{eq:range} throughout,
with $\eta=10^{-7}$. Let $B,C$ be the largest upper endpoints
in the two coordinates. For each prime $p$ set
$i=i(p)=\lfloor10^6\log_X p\rfloor$. Use two disjoint
sets of indices $\mathcal V,\mathcal W$, each a union
of half-open intervals of integers, with weights
$0<z_i\le1$, $y_i>0$ constant on each of the intervals.
Take $z_i=1$ elsewhere.

For rectangle $a$ with sides $[l,h]$ and $[l',h']$ put
\[
  J_{a,\mathcal V}=[l,h-20],\qquad
  J_{a,\mathcal W}=[l',h'-10].
\]
In each of $\mathcal V,\mathcal W$ select subsets of
distinct prime divisors of $\ell$ with indices in that set.
Use at most 20 primes in the first, at most 10 in the second,
requiring the sum of indices to lie in the corresponding $J$.
Thus the two products are admissible divisors because each
index was rounded down by less than one unit. Define
\[
 F_a(\ell)=\Big(\prod_{p\mid\ell} z_{i(p)}\Big)
      \sum_{S_1,S_2}\ \prod_{p\in S_1\cup S_2} y_{i(p)}
\]
where the sum uses these pairs of subsets.
Since $F_a>0$ implies $\ell\in\cD$, Cauchy--Schwarz gives
\begin{equation}\label{eq:CS}
 \mathbb P(\ell\in\cD)\ \ge\
       \frac{\big(\sum_a c_a\mathbb E F_a\big)^2}
            {\sum_{a,b}c_a c_b\mathbb E(F_a F_b)}
\end{equation}
for nonnegative weights $c_a$ with nonzero denominator.
The factors $z_i$ reduce the contribution of integers
with many possible selections.

\subsect{The limiting sums}
For either index set $\mathcal U=\mathcal V,\mathcal W$ put
\[
 \sum_{n\ge0}D_n(u) Z^n
     =\exp\left(\sum_{i\in\mathcal U} u_i\log(1+1/i) Z^i\right),
 \qquad
 I_a(r;u)=\sum_{\substack{n\ge0\\n+r\in J_{a,\mathcal U}}}D_n(u).
\]
Products of vectors in the arguments are entrywise.
Our choices below have all indices at least 200, those in
$\mathcal W$ at least 10000 and $C\le100000$.
Also $\sum_{i\in\mathcal V}z_i y_i\log(1+1/i)<4$.
Set
\begin{align}
 E_{a,\mathcal U}
      &= I_a(0;zy)-\ind_{\mathcal U=\mathcal V}
                               \frac{22\cdot4^{21}}{18\cdot21!},
                                \label{eq:onecount}\\
 M_{ab,\mathcal U}
      &=\sum_{r\ge0}D_r(z^2 y^2)
               I_a(r;z^2 y) I_b(r;z^2 y). \label{eq:twocount}
\end{align}
Here the sum over $r$ is finite since both intervals are bounded.

For $m=1,2$ and any interval of indices $I$ define
\[
 x_m(I)=\sum_{i\in I}(1-z_i^m)\log(1+1/i),\qquad
                 P_k(x)=\sum_{\nu=0}^k(-x)^\nu/\nu! .
\]
We use $z_i=1$ for $i\ge20000$.
Define the two factors
\begin{align*}
  p_*&=P_{11}\big(x_1([200,20000))\big),\\
  q_*&=P_{14}\big(x_2([200,5000))\big)
                       P_8\big(x_2([5000,20000))\big).
\end{align*}
We will check positivity of the $E_{a,\mathcal U}$ and $p_*$
and the size condition
\begin{equation}\label{eq:costcount}
      2\max_a(h_a+h'_a)+230000<500000 ,
\end{equation}
where $h_a,h'_a$ are the original upper endpoints.
Under these conditions we have
\begin{equation}\label{eq:limits}
 \begin{split}
 \liminf_{X\to\infty}\mathbb E F_a
               &\ge p_* E_{a,\mathcal V} E_{a,\mathcal W},\\
 \limsup_{X\to\infty}\mathbb E(F_a F_b)
               &\le q_* M_{ab,\mathcal V} M_{ab,\mathcal W}.
 \end{split}
\end{equation}

\begin{proof}
Expand the selections, using their union in the second
moment. For each prime in the index sets outside this union,
the remaining factor is $1-(1-z_i^m)\ind_{p\mid\ell}$
for moment $m$. Use the Bonferroni lower bound through
degree 11 for $m=1$. For $m=2$ split the primes at
index 5000 and multiply the upper bounds through degrees
14 and 8. These upper bounds are nonnegative since they
majorize nonnegative products. The inequalities follow
also by using independent events of probabilities
$(1-z_i^m)\ind_{p\mid\ell}$ at fixed $\ell$.

Every term now counts multiples of a product of distinct
primes. Beyond the selected primes the product uses
at most $\max(11\cdot20000,14\cdot5000+8\cdot20000)=230000$
units of exponent. Thus by \eqref{eq:costcount} all products
are below $X^{1/2}$ and each has a bounded number of
decompositions, since the total numbers of primes and
their possible roles are bounded. The weights are bounded.
Replacing the proportion of multiples by the reciprocal
product incurs total error $O_c(X^{1/2}/Y)=o(1)$.

For each fixed index $i$ Mertens' theorem gives
\[
                \sum_{i(p)=i}p^{-1}=\log(1+1/i)+o(1).
\]
After extracting intersections, we may factor the remaining
reciprocal sums independently. Any extra coincidences of
primes cost $o(1)$ by $\sum_{p\ge X^{0.0002}}p^{-2}=o(1)$
and bounded reciprocal sums on all other indices.
Unordered subsets of size $\nu$ contribute the factorial
divisor $\nu!$. Thus the unused primes give precisely
$p_*,q_*$ in the limit of the truncated expansions.

For one selection in $\mathcal U$ the contribution without
the cardinality cutoff is $I_a(0;zy)$. In $\mathcal W$
the cutoff is automatic. In $\mathcal V$ the removed tail
is at most $\sum_{\nu\ge21}4^\nu/\nu!
 \le22\cdot4^{21}/(18\cdot21!)$. For two selections
separate their intersection of index sum $r$ and the two
differences. The weights are respectively $z_i^2 y_i^2$
and $z_i^2 y_i$ on either difference. Dropping the
cardinality constraints in these nonnegative sums gives
\eqref{eq:twocount}. This proves \eqref{eq:limits}.
\end{proof}

\section{Numerical lower bounds}\label{sec:certificate}

We give all the parameters and rounding rules for
\eqref{eq:CS}. The file \texttt{dilations\_checks.py}
implements them using integers and rational numbers.

\subsect{Rectangles and prime weights}
For a given $d$, begin with the two intervals
\[
  \left[16d+1,\left\lfloor\frac{499999-31d}{17}\right\rfloor\right],
  \qquad
  \left[18d+1,\left\lfloor\frac{499999-23d}{13}\right\rfloor\right].
\]
Omit intervals of nonpositive length. If they overlap,
start the second at the right endpoint of the first.
For each remaining $[a,b]$ take cut points
$a+\lfloor(b-a)i/n\rfloor$ for $0\le i\le n$
with $n$ from Table~\ref{tab:values}.
For a strip $[l,h]$ between successive cuts take, for
$j=1,2,3$, the interval of second coordinates with endpoints
\begin{align*}
 l'&=\max\left(\left\lceil(500000+17d)/5\right\rceil-l,
                                        jh+6d\right)+1,\\
 h'&=\left\lfloor(499999-15d-(4-j)h)/5\right\rfloor .
\end{align*}
For the first line of percentages in \eqref{eq:table}
use $j=1$ only. For the second take the union for all $j$.
Omit intervals with $h'\le l'$, merge meeting intervals
within this strip and retain rectangles with $l+20\le h$,
$l'+10\le h'$. These choices enforce the strict inequalities
in \eqref{eq:rows} and \eqref{eq:range} throughout, including
a gap of at least $1/5$ of a unit for the upper bound on $w$.
Check $h+h'\le140000$ as well.

\begin{table}[ht]
\centering
\begin{tabular}{crrr rrr rrr}
\toprule
List & $a_0$&$a_1$&$a_2$&$z_1$&$z_2$&$z_3$&$y_3$&$y_4$&$y_5$\\
\midrule
0&200&3200&19000&52&58&75&110&42&67\\
1&200&3000&11000&54&66&70&120&60&75\\
2&200&3000&11000&60&70&77&110&85&72\\
\bottomrule
\end{tabular}
\caption{Cut points and weights. The last six columns
are in hundredths and the subscripts denote bands.}\label{tab:weights}
\end{table}

The five bands have successive endpoints
$a_0,a_1,a_2,20000,B,C$, using Table~\ref{tab:weights}
and the largest upper endpoints defined in
Section~\ref{sec:density}. Include the left endpoint of
each band and exclude the right. Use bands 1, 2 and 4 for
$\mathcal V$ and bands 3 and 5 for $\mathcal W$.
Use $z=1$ on bands 4 and 5 and $y=1$ on bands 1 and 2.
In each row one checks $20000<B<C$, the index and mass
bounds above \eqref{eq:onecount}, and \eqref{eq:costcount}.

\subsect{Outward rounding}
To bound the three arguments of $P_k$, sum the logarithms
on a band $[l,h)$ as $\log(h/l)$, splitting at 5000
where needed. Split ratios into factors $r\in[1,2]$ by
successively doubling the lower endpoint until the last
piece. For $z=(r-1)/(r+1)$ enclose $\log r$ between
\[
   S=2\sum_{\nu=0}^{19}\frac{z^{2\nu+1}}{2\nu+1}
              \quad\text{and}\quad
   S+\frac{2z^{41}}{41(1-z^2)} .
\]
Round the upper bound for the argument of $P_{11}$ up
to a multiple of $10^{-6}$ and the lower bounds for the
other two down to this precision. Since $P_k'=-P_{k-1}$
and even truncations are positive on the positive axis,
$P_{11}$ is decreasing. The arguments of $P_{14},P_8$
are at most $3,2$ respectively and
$P_{13}(3),P_7(2)>0$, so both decrease on the intervals used.
The rounded lower bound on $p_*$ is positive.

For the other factors use $D_0=1$ and
\begin{equation}\label{eq:rec}
        n D_n(u)=\sum_{\substack{i\in\mathcal U\\i\le n}}
                        i\log(1+1/i) u_i D_{n-i}(u).
\end{equation}
This follows by logarithmic differentiation of the generating
function. For these recurrences split the first band also
at index 500. On each resulting band $[l,h)$ use
\[
  \frac{2l}{2l+1}\le
        i\log(1+1/i)=\int_0^1\frac{i}{i+t}\dd t
                             \le 1-\frac1{2h}.
\]
The lower bound follows by convexity at $t=1/2$ and
the upper by integrating $1-t/h$.
Set $T=10^{14}$. Store $T D_n$ as integers, rounding down
for \eqref{eq:onecount} and up for \eqref{eq:twocount}.
At each $n$ sum the earlier integers within each band,
multiply by the corresponding rational factor and round
in the required direction. Add the band totals, divide
by $n$ and round again. The coefficients in \eqref{eq:rec}
are nonnegative, so induction gives the desired enclosures.
Only indices up to the largest right endpoint of the
corresponding $J$ are needed. Check positivity after the
tail subtraction in \eqref{eq:onecount}.

\subsect{Choosing weights for the rectangles}
Compute the right sides of \eqref{eq:limits} with these
bounds. Multiply by $T$ and round down for the first to
an integer $e_a$, up for the second to $H_{ab}$.
Start all $c_a$ at zero and make 24 passes in order of
increasing strip and then increasing second coordinate,
replacing each $c_a$ in turn by
\[
     \max\left(0,\left\lfloor
       \frac{10^6 e_a-\sum_{b\ne a}H_{ab}c_b}{H_{aa}}
                                      \right\rfloor\right).
\]
Only the final nonnegative vector matters, with no assumption
of convergence. By \eqref{eq:CS} and \eqref{eq:limits} the
lower density is at least
\[
       \frac{(\sum_a c_a e_a)^2}{T\sum_{a,b}c_a c_b H_{ab}}.
\]
Table~\ref{tab:values} gives the floor of $10^8$ times this
quotient. The resulting bounds imply \eqref{eq:table}
and complete the proof of Theorem~\ref{th:density}.

\begin{table}[ht]
\centering
\begin{tabular}{rrr rr rr}
\toprule
&&&\multicolumn{2}{c}{$j=1$}&\multicolumn{2}{c}{All $j$}\\
\cmidrule(lr){4-5}\cmidrule(lr){6-7}
$d$& $n$& List & Rectangles & Floor & Rectangles & Floor \\ \midrule
1000&5&0&8&5583928&12&11644068\\
1200&7&0&12&5083065&17&10508267\\
1250&9&0&16&5053027&23&10246775\\
1500&6&0&10&2753063&17&7523281\\
1600&6&0&10&2117865&21&5676461\\
1667&6&1&6&2140388&9&4463035\\
1800&6&1&6&1316725&11&2690576\\
1900&5&2&5&644784&6&703422\\
1940&1&2&1&158567&1&158567\\
\bottomrule
\end{tabular}
\caption{Input choices and certified lower bounds in units
of $10^{-8}$ of the integers in $(cY,Y]$.}\label{tab:values}
\end{table}

\newcommand{\hc}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}

\end{document}